\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor,pict2e}
\definecolor{oddblue}{HTML}{076397}
\definecolor{evenred}{HTML}{B2431C}
\definecolor{band}{HTML}{FBE6AD}
\definecolor{edge}{HTML}{BA8D2A}
\usepackage[hcentering,width=150mm,height=233mm,headheight=14pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{deep}{HTML}{123F59}
\definecolor{citegreen}{HTML}{005C5A}
\hypersetup{pdftitle={Disconnected closures of complex divisor sums on vertical lines},pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers XL},colorlinks=true,citecolor=citegreen,urlcolor=citegreen,linkcolor=deep}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathcal P}

\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\meas}{meas}

\begin{document}
\title[Disconnected closures of complex divisor sums]{Disconnected closures of complex\\ divisor sums on vertical lines}
\author{Rui Hao}
\subjclass[2020]{11N64, 11N37, 11K41}
\keywords{Complex divisor sums, connectedness, vertical distribution, prime phases}
\newcommand{\TT}{\mathbb T}
\newcommand{\clo}{\mathcal S}
\newcommand{\gp}{g_{\PP}}
\newcommand{\cp}{c_{\PP}}
\newcommand{\low}{\underline d_{\PP}}
\newcommand{\upp}{\overline d_{\PP}}
\date{}
\dedicatory{\upshape This is the fortieth paper in the series \emph{Complex Geometry of Integers}.}
\begin{abstract}
For each $a>1$, a set of heights $b$ of positive lower density gives
a disconnected closure of the values of $\sum_{d\mid n}d^{-a+ib}$.
For its upper and lower densities $d$ we obtain
$(a-1)\log\log(1/d)\to 0.3989623467\ldots$ as $a$ decreases to one.
A cubic equation and an exponential integral specify the constant.
We compare the largest possible gap among the small prime factors
with the disk filled by the remaining primes. A mean square estimate
transfers infinitely many conditions on independent phases to one
real height. We also treat integers supported on primes congruent to
one modulo four. At $a=9/5$ and $b=\pi/\log 3$ an empty sector
separates the values at odd and even integers.
\end{abstract}
\maketitle

\noindent\textbf{\color{deep}A gap between odd and even integers.}
For $s=-9/5$, the values of $\sigma_s(n)=\sum_{d\mid n}d^s$ are
dense in $[1,\zeta(9/5)]$. Indeed, the closure is connected by
\cite[Theorem~1.1]{Defant}, and the Euler product gives the upper
endpoint. Keep the real part fixed and put $s=-9/5+\ii\pi/\log 3$.
Now $3^s=-3^{-9/5}$, so multiplying $1$ or $2$ by $3$ shortens
the corresponding vector without changing its direction.

\medskip
\noindent\begin{minipage}[c]{0.49\linewidth}
\centering
\begingroup
\setlength{\unitlength}{1pt}
\begin{picture}(198,188)
\sffamily\scriptsize
\color{deep!18}\linethickness{0.25pt}
\polyline(40.00,14.00)(40.00,178.00)
\put(40.00,6.00){\makebox(0,0){\color{deep}0.7}}
\polyline(80.00,14.00)(80.00,178.00)
\put(80.00,6.00){\makebox(0,0){\color{deep}0.8}}
\polyline(120.00,14.00)(120.00,178.00)
\put(120.00,6.00){\makebox(0,0){\color{deep}0.9}}
\polyline(160.00,14.00)(160.00,178.00)
\put(160.00,6.00){\makebox(0,0){\color{deep}1.0}}
\polyline(20.00,14.00)(190.00,14.00)
\put(16.00,14.00){\makebox(0,0)[r]{\color{deep}$-0.1$}}
\polyline(20.00,54.00)(190.00,54.00)
\put(16.00,54.00){\makebox(0,0)[r]{\color{deep}$0.0$}}
\polyline(20.00,94.00)(190.00,94.00)
\put(16.00,94.00){\makebox(0,0)[r]{\color{deep}$0.1$}}
\polyline(20.00,134.00)(190.00,134.00)
\put(16.00,134.00){\makebox(0,0)[r]{\color{deep}$0.2$}}
\polyline(20.00,174.00)(190.00,174.00)
\put(16.00,174.00){\makebox(0,0)[r]{\color{deep}$0.3$}}
\color{deep!50}\polyline(20.00,54.00)(190.00,54.00)
\color{band}\polygon*(20.00,72.18)(190.00,84.07)(190.00,98.44)(20.00,80.87)
\color{edge}\polyline(20.00,72.18)(190.00,84.07)
\polyline(190.00,98.44)(20.00,80.87)
\newcommand{\markpt}[2]{\put(#1,#2){\circle*{1.4}}}
\color{oddblue}
\markpt{99.5}{37.5}
\markpt{100}{38}
\markpt{100.5}{35}
\markpt{100.5}{35.5}
\markpt{100.5}{36}
\markpt{100.5}{37}
\markpt{100.5}{39}
\markpt{101}{34.5}
\markpt{101}{35}
\markpt{101}{35.5}
\markpt{101}{36.5}
\markpt{101}{37.5}
\markpt{101.5}{34.5}
\markpt{101.5}{35}
\markpt{101.5}{35.5}
\markpt{101.5}{36}
\markpt{101.5}{36.5}
\markpt{101.5}{37}
\markpt{101.5}{38.5}
\markpt{102}{34.5}
\markpt{102}{35}
\markpt{102}{36.5}
\markpt{102}{37}
\markpt{102}{56}
\markpt{102}{56.5}
\markpt{102}{58}
\markpt{102.5}{34.5}
\markpt{102.5}{35}
\markpt{102.5}{37}
\markpt{102.5}{38}
\markpt{102.5}{39}
\markpt{102.5}{39.5}
\markpt{102.5}{56}
\markpt{102.5}{56.5}
\markpt{102.5}{57}
\markpt{102.5}{57.5}
\markpt{103}{38}
\markpt{103}{40}
\markpt{103}{53.5}
\markpt{103}{54}
\markpt{103}{54.5}
\markpt{103}{55}
\markpt{103}{55.5}
\markpt{103}{56.5}
\markpt{103}{57}
\markpt{103}{57.5}
\markpt{103.5}{37.5}
\markpt{103.5}{38}
\markpt{103.5}{38.5}
\markpt{103.5}{39.5}
\markpt{103.5}{53.5}
\markpt{103.5}{54}
\markpt{103.5}{54.5}
\markpt{103.5}{55}
\markpt{103.5}{55.5}
\markpt{103.5}{56}
\markpt{104}{37.5}
\markpt{104}{40}
\markpt{104}{53}
\markpt{104}{53.5}
\markpt{104}{54}
\markpt{104}{55}
\markpt{104}{55.5}
\markpt{104}{56}
\markpt{104.5}{37.5}
\markpt{104.5}{38}
\markpt{104.5}{39}
\markpt{104.5}{53}
\markpt{104.5}{53.5}
\markpt{104.5}{54}
\markpt{104.5}{56}
\markpt{104.5}{57}
\markpt{104.5}{57.5}
\markpt{104.5}{58}
\markpt{104.5}{59}
\markpt{104.5}{59.5}
\markpt{105}{37}
\markpt{105}{37.5}
\markpt{105}{39.5}
\markpt{105}{53.5}
\markpt{105}{54}
\markpt{105}{56.5}
\markpt{105}{57}
\markpt{105}{57.5}
\markpt{105}{58}
\markpt{105}{58.5}
\markpt{105}{59}
\markpt{105}{60.5}
\markpt{105.5}{37}
\markpt{105.5}{37.5}
\markpt{105.5}{38}
\markpt{105.5}{39}
\markpt{105.5}{56.5}
\markpt{105.5}{57}
\markpt{105.5}{58}
\markpt{105.5}{58.5}
\markpt{106}{37}
\markpt{106}{39.5}
\markpt{106}{56.5}
\markpt{106}{58.5}
\markpt{106}{59}
\markpt{106.5}{37}
\markpt{106.5}{37.5}
\markpt{106.5}{56.5}
\markpt{106.5}{57}
\markpt{106.5}{58.5}
\markpt{107}{35.5}
\markpt{107}{36.5}
\markpt{107}{56}
\markpt{107}{56.5}
\markpt{107}{57.5}
\markpt{107}{58}
\markpt{107}{58.5}
\markpt{107}{59}
\markpt{107}{60}
\markpt{107.5}{34.5}
\markpt{107.5}{35}
\markpt{107.5}{36.5}
\markpt{107.5}{37}
\markpt{107.5}{40.5}
\markpt{107.5}{56}
\markpt{107.5}{56.5}
\markpt{107.5}{57}
\markpt{107.5}{57.5}
\markpt{107.5}{58}
\markpt{107.5}{58.5}
\markpt{108}{28}
\markpt{108}{29}
\markpt{108}{29.5}
\markpt{108}{34.5}
\markpt{108}{35}
\markpt{108}{35.5}
\markpt{108}{37}
\markpt{108}{42.5}
\markpt{108}{56}
\markpt{108}{56.5}
\markpt{108}{58}
\markpt{108}{58.5}
\markpt{108.5}{27.5}
\markpt{108.5}{30}
\markpt{108.5}{31.5}
\markpt{108.5}{34.5}
\markpt{108.5}{35}
\markpt{108.5}{36}
\markpt{108.5}{36.5}
\markpt{108.5}{37}
\markpt{108.5}{37.5}
\markpt{108.5}{40.5}
\markpt{108.5}{56}
\markpt{108.5}{56.5}
\markpt{109}{27.5}
\markpt{109}{28}
\markpt{109}{28.5}
\markpt{109}{29}
\markpt{109}{29.5}
\markpt{109}{34.5}
\markpt{109}{35}
\markpt{109}{35.5}
\markpt{109}{36}
\markpt{109}{36.5}
\markpt{109}{37}
\markpt{109}{38.5}
\markpt{109}{56}
\markpt{109}{60}
\markpt{109}{61}
\markpt{109.5}{27}
\markpt{109.5}{27.5}
\markpt{109.5}{29.5}
\markpt{109.5}{30}
\markpt{109.5}{34.5}
\markpt{109.5}{35}
\markpt{109.5}{36}
\markpt{109.5}{36.5}
\markpt{109.5}{37}
\markpt{109.5}{54.5}
\markpt{109.5}{55}
\markpt{109.5}{55.5}
\markpt{109.5}{56}
\markpt{109.5}{56.5}
\markpt{109.5}{59}
\markpt{109.5}{59.5}
\markpt{109.5}{61.5}
\markpt{110}{27}
\markpt{110}{27.5}
\markpt{110}{28}
\markpt{110}{34.5}
\markpt{110}{37}
\markpt{110}{38}
\markpt{110}{39}
\markpt{110}{53.5}
\markpt{110}{54}
\markpt{110}{54.5}
\markpt{110}{55}
\markpt{110}{56}
\markpt{110}{57.5}
\markpt{110}{59}
\markpt{110}{59.5}
\markpt{110.5}{34.5}
\markpt{110.5}{39.5}
\markpt{110.5}{47.5}
\markpt{110.5}{48.5}
\markpt{110.5}{49}
\markpt{110.5}{53.5}
\markpt{110.5}{54}
\markpt{110.5}{54.5}
\markpt{110.5}{55}
\markpt{110.5}{55.5}
\markpt{110.5}{56}
\markpt{110.5}{56.5}
\markpt{110.5}{59}
\markpt{110.5}{59.5}
\markpt{111}{30.5}
\markpt{111}{31}
\markpt{111}{31.5}
\markpt{111}{32.5}
\markpt{111}{37.5}
\markpt{111}{38}
\markpt{111}{39}
\markpt{111}{46.5}
\markpt{111}{47.5}
\markpt{111}{48.5}
\markpt{111}{49}
\markpt{111}{50}
\markpt{111}{51}
\markpt{111}{53.5}
\markpt{111}{54}
\markpt{111}{54.5}
\markpt{111}{55}
\markpt{111}{56}
\markpt{111}{57.5}
\markpt{111.5}{33}
\markpt{111.5}{37}
\markpt{111.5}{37.5}
\markpt{111.5}{39.5}
\markpt{111.5}{46.5}
\markpt{111.5}{47}
\markpt{111.5}{47.5}
\markpt{111.5}{48.5}
\markpt{111.5}{49}
\markpt{111.5}{53.5}
\markpt{111.5}{54}
\markpt{111.5}{54.5}
\markpt{111.5}{55}
\markpt{111.5}{55.5}
\markpt{111.5}{56}
\markpt{112}{30.5}
\markpt{112}{31}
\markpt{112}{37}
\markpt{112}{37.5}
\markpt{112}{46.5}
\markpt{112}{47}
\markpt{112}{49}
\markpt{112}{49.5}
\markpt{112}{53}
\markpt{112}{53.5}
\markpt{112}{55.5}
\markpt{112}{56}
\markpt{112}{57}
\markpt{112}{57.5}
\markpt{112}{58.5}
\markpt{112.5}{37.5}
\markpt{112.5}{38.5}
\markpt{112.5}{39}
\markpt{112.5}{46.5}
\markpt{112.5}{47}
\markpt{112.5}{53.5}
\markpt{112.5}{54}
\markpt{112.5}{56.5}
\markpt{112.5}{57}
\markpt{112.5}{59}
\markpt{112.5}{60.5}
\markpt{113}{30}
\markpt{113}{30.5}
\markpt{113}{31.5}
\markpt{113}{37}
\markpt{113}{37.5}
\markpt{113}{50.5}
\markpt{113}{56.5}
\markpt{113}{57}
\markpt{113}{57.5}
\markpt{113}{58.5}
\markpt{113.5}{30}
\markpt{113.5}{32}
\markpt{113.5}{36.5}
\markpt{113.5}{37}
\markpt{113.5}{38.5}
\markpt{113.5}{50}
\markpt{113.5}{51.5}
\markpt{113.5}{52.5}
\markpt{113.5}{56.5}
\markpt{113.5}{59}
\markpt{114}{30}
\markpt{114}{36.5}
\markpt{114}{37}
\markpt{114}{39}
\markpt{114}{49.5}
\markpt{114}{50}
\markpt{114}{52}
\markpt{114}{56.5}
\markpt{114}{57}
\markpt{114}{58}
\markpt{114.5}{36.5}
\markpt{114.5}{37}
\markpt{114.5}{50}
\markpt{114.5}{56.5}
\markpt{114.5}{58}
\markpt{114.5}{58.5}
\markpt{114.5}{59}
\markpt{114.5}{60}
\markpt{115}{40}
\markpt{115}{56}
\markpt{115}{56.5}
\markpt{115}{57}
\markpt{115}{58.5}
\markpt{115.5}{27.5}
\markpt{115.5}{28}
\markpt{115.5}{49.5}
\markpt{115.5}{50}
\markpt{115.5}{51}
\markpt{115.5}{56.5}
\markpt{115.5}{58}
\markpt{115.5}{58.5}
\markpt{116}{27}
\markpt{116}{27.5}
\markpt{116}{29}
\markpt{116}{33}
\markpt{116}{40}
\markpt{116}{49}
\markpt{116}{49.5}
\markpt{116}{51.5}
\markpt{116}{52}
\markpt{116}{56}
\markpt{116}{56.5}
\markpt{116.5}{27}
\markpt{116.5}{27.5}
\markpt{116.5}{28}
\markpt{116.5}{29.5}
\markpt{116.5}{49}
\markpt{116.5}{49.5}
\markpt{116.5}{56}
\markpt{116.5}{56.5}
\markpt{117}{27}
\markpt{117}{27.5}
\markpt{117}{29}
\markpt{117}{59.5}
\markpt{117}{60}
\markpt{117}{61}
\markpt{117.5}{27}
\markpt{117.5}{27.5}
\markpt{117.5}{29}
\markpt{117.5}{29.5}
\markpt{117.5}{59.5}
\markpt{117.5}{61.5}
\markpt{118}{27}
\markpt{118}{27.5}
\markpt{118}{47.5}
\markpt{118}{49}
\markpt{118}{52.5}
\markpt{118}{59.5}
\markpt{118.5}{30.5}
\markpt{118.5}{46.5}
\markpt{118.5}{47}
\markpt{118.5}{48.5}
\markpt{118.5}{49}
\markpt{118.5}{49.5}
\markpt{118.5}{52.5}
\markpt{119}{30.5}
\markpt{119}{46.5}
\markpt{119}{47}
\markpt{119}{47.5}
\markpt{119}{49}
\markpt{119}{50.5}
\markpt{119.5}{30}
\markpt{119.5}{46.5}
\markpt{119.5}{47}
\markpt{119.5}{48}
\markpt{119.5}{48.5}
\markpt{120}{46.5}
\markpt{120}{49}
\markpt{120.5}{46.5}
\markpt{120.5}{47}
\markpt{121}{29.5}
\markpt{121}{30}
\markpt{121}{50}
\markpt{121}{50.5}
\markpt{121}{51.5}
\markpt{121.5}{50}
\markpt{121.5}{52}
\markpt{122}{29.5}
\markpt{122}{49.5}
\markpt{122}{50}
\markpt{122.5}{51}
\markpt{123}{50}
\markpt{123}{51.5}
\markpt{123.5}{49}
\markpt{123.5}{49.5}
\markpt{123.5}{51}
\markpt{124}{49}
\markpt{124}{51.5}
\markpt{124.5}{49}
\markpt{124.5}{49.5}
\markpt{125}{52.5}
\markpt{126}{52.5}
\markpt{154}{34.5}
\markpt{154.5}{32}
\markpt{154.5}{32.5}
\markpt{154.5}{33}
\markpt{154.5}{34}
\markpt{154.5}{35.5}
\markpt{155}{31.5}
\markpt{155}{32.5}
\markpt{155}{33}
\markpt{155}{33.5}
\markpt{155}{34.5}
\markpt{155}{36.5}
\markpt{155}{37}
\markpt{155.5}{31.5}
\markpt{155.5}{32}
\markpt{155.5}{32.5}
\markpt{155.5}{33}
\markpt{155.5}{33.5}
\markpt{155.5}{34}
\markpt{155.5}{34.5}
\markpt{156}{31.5}
\markpt{156}{32}
\markpt{156}{32.5}
\markpt{156}{33.5}
\markpt{156}{34.5}
\markpt{156}{35}
\markpt{156}{36}
\markpt{156.5}{31.5}
\markpt{156.5}{32}
\markpt{156.5}{32.5}
\markpt{156.5}{33}
\markpt{156.5}{33.5}
\markpt{156.5}{34}
\markpt{157}{31}
\markpt{157}{31.5}
\markpt{157}{32}
\markpt{157}{33.5}
\markpt{157}{34}
\markpt{157}{34.5}
\markpt{157}{54}
\markpt{157}{56}
\markpt{157}{57}
\markpt{157}{58.5}
\markpt{157.5}{31}
\markpt{157.5}{31.5}
\markpt{157.5}{32}
\markpt{157.5}{34}
\markpt{157.5}{34.5}
\markpt{157.5}{35.5}
\markpt{157.5}{36.5}
\markpt{157.5}{37.5}
\markpt{157.5}{38}
\markpt{157.5}{54}
\markpt{157.5}{55}
\markpt{157.5}{56}
\markpt{157.5}{56.5}
\markpt{157.5}{57.5}
\markpt{157.5}{58}
\markpt{158}{31.5}
\markpt{158}{32}
\markpt{158}{35}
\markpt{158}{37}
\markpt{158}{38}
\markpt{158}{38.5}
\markpt{158}{39.5}
\markpt{158}{53}
\markpt{158}{53.5}
\markpt{158}{54}
\markpt{158}{54.5}
\markpt{158}{55}
\markpt{158}{55.5}
\markpt{158}{56}
\markpt{158}{56.5}
\markpt{158}{57}
\markpt{158}{57.5}
\markpt{158.5}{35}
\markpt{158.5}{35.5}
\markpt{158.5}{36}
\markpt{158.5}{37}
\markpt{158.5}{37.5}
\markpt{158.5}{53.5}
\markpt{158.5}{54}
\markpt{158.5}{54.5}
\markpt{158.5}{55}
\markpt{158.5}{55.5}
\markpt{158.5}{56}
\markpt{158.5}{57}
\markpt{158.5}{57.5}
\markpt{158.5}{58}
\markpt{159}{35}
\markpt{159}{37.5}
\markpt{159}{38}
\markpt{159}{53}
\markpt{159}{53.5}
\markpt{159}{54}
\markpt{159}{54.5}
\markpt{159}{55}
\markpt{159}{55.5}
\markpt{159}{56}
\markpt{159.5}{35}
\markpt{159.5}{35.5}
\markpt{159.5}{53}
\markpt{159.5}{53.5}
\markpt{159.5}{54}
\markpt{159.5}{55.5}
\markpt{159.5}{56}
\markpt{159.5}{56.5}
\markpt{159.5}{59.5}
\markpt{160}{34.5}
\markpt{160}{35}
\markpt{160}{35.5}
\markpt{160}{36.5}
\markpt{160}{37}
\markpt{160}{53}
\markpt{160}{53.5}
\markpt{160}{54}
\markpt{160}{57.5}
\markpt{160}{58}
\markpt{160}{59}
\markpt{160}{60.5}
\markpt{160}{61.5}
\markpt{160.5}{34.5}
\markpt{160.5}{36}
\markpt{160.5}{36.5}
\markpt{160.5}{37.5}
\markpt{160.5}{38}
\markpt{160.5}{39}
\markpt{160.5}{53.5}
\markpt{160.5}{54}
\markpt{160.5}{57}
\markpt{160.5}{57.5}
\markpt{160.5}{58}
\markpt{160.5}{58.5}
\markpt{160.5}{59.5}
\markpt{161}{34.5}
\markpt{161}{35}
\markpt{161}{35.5}
\markpt{161}{36}
\markpt{161}{36.5}
\markpt{161}{37}
\markpt{161}{56.5}
\markpt{161}{57}
\markpt{161}{57.5}
\markpt{161}{58}
\markpt{161}{58.5}
\markpt{161}{59}
\markpt{161}{59.5}
\markpt{161.5}{34.5}
\markpt{161.5}{36.5}
\markpt{161.5}{37}
\markpt{161.5}{56.5}
\markpt{161.5}{57}
\markpt{161.5}{59.5}
\markpt{161.5}{60}
\markpt{162}{34}
\markpt{162}{34.5}
\markpt{162}{35}
\markpt{162}{56.5}
\markpt{162}{57}
\markpt{162}{57.5}
\markpt{162}{59}
\markpt{162.5}{34.5}
\markpt{162.5}{35}
\markpt{162.5}{57}
\markpt{162.5}{57.5}
\markpt{162.5}{58.5}
\markpt{162.5}{60}
\markpt{163}{38.5}
\markpt{163}{56}
\markpt{163}{56.5}
\markpt{163}{57}
\markpt{163}{57.5}
\markpt{163}{58}
\markpt{163}{59}
\markpt{163}{61}
\markpt{163.5}{24.5}
\markpt{163.5}{25}
\markpt{163.5}{38}
\markpt{163.5}{40}
\markpt{163.5}{56}
\markpt{163.5}{56.5}
\markpt{163.5}{57}
\markpt{163.5}{57.5}
\markpt{163.5}{58}
\markpt{163.5}{58.5}
\markpt{163.5}{59}
\markpt{164}{23.5}
\markpt{164}{24}
\markpt{164}{24.5}
\markpt{164}{25.5}
\markpt{164}{26}
\markpt{164}{37.5}
\markpt{164}{40.5}
\markpt{164}{56}
\markpt{164}{56.5}
\markpt{164}{59}
\markpt{164}{59.5}
\markpt{164.5}{23.5}
\markpt{164.5}{24}
\markpt{164.5}{25}
\markpt{164.5}{25.5}
\markpt{164.5}{26}
\markpt{164.5}{26.5}
\markpt{164.5}{27}
\markpt{164.5}{37.5}
\markpt{164.5}{38}
\markpt{164.5}{56}
\markpt{164.5}{56.5}
\markpt{164.5}{57}
\markpt{165}{23}
\markpt{165}{23.5}
\markpt{165}{24}
\markpt{165}{24.5}
\markpt{165}{25}
\markpt{165}{25.5}
\markpt{165}{26}
\markpt{165}{28}
\markpt{165}{56.5}
\markpt{165}{61}
\markpt{165.5}{23}
\markpt{165.5}{23.5}
\markpt{165.5}{25}
\markpt{165.5}{25.5}
\markpt{165.5}{26}
\markpt{165.5}{60}
\markpt{165.5}{62}
\markpt{166}{23}
\markpt{166}{23.5}
\markpt{166}{26}
\markpt{166}{60}
\markpt{166}{63}
\markpt{166.5}{23}
\markpt{166.5}{23.5}
\markpt{166.5}{29.5}
\markpt{166.5}{48.5}
\markpt{166.5}{60}
\markpt{166.5}{60.5}
\markpt{167}{27}
\markpt{167}{27.5}
\markpt{167}{46}
\markpt{167}{46.5}
\markpt{167}{47.5}
\markpt{167}{48}
\markpt{167}{49}
\markpt{167.5}{26.5}
\markpt{167.5}{27}
\markpt{167.5}{29}
\markpt{167.5}{45.5}
\markpt{167.5}{46.5}
\markpt{167.5}{47}
\markpt{167.5}{47.5}
\markpt{167.5}{48}
\markpt{167.5}{48.5}
\markpt{167.5}{49}
\markpt{167.5}{50}
\markpt{168}{26.5}
\markpt{168}{29.5}
\markpt{168}{45.5}
\markpt{168}{46}
\markpt{168}{46.5}
\markpt{168}{47}
\markpt{168}{47.5}
\markpt{168}{48}
\markpt{168.5}{26.5}
\markpt{168.5}{27}
\markpt{168.5}{28.5}
\markpt{168.5}{45}
\markpt{168.5}{45.5}
\markpt{168.5}{46}
\markpt{168.5}{47.5}
\markpt{168.5}{48}
\markpt{168.5}{48.5}
\markpt{169}{29}
\markpt{169}{45}
\markpt{169}{45.5}
\markpt{169}{46}
\markpt{169}{52}
\markpt{169.5}{26}
\markpt{169.5}{26.5}
\markpt{169.5}{27}
\markpt{169.5}{45.5}
\markpt{169.5}{46}
\markpt{169.5}{52.5}
\markpt{169.5}{53.5}
\markpt{170}{26}
\markpt{170}{28}
\markpt{170}{49.5}
\markpt{170}{50}
\markpt{170}{51}
\markpt{170}{51.5}
\markpt{170.5}{26}
\markpt{170.5}{29}
\markpt{170.5}{49}
\markpt{170.5}{49.5}
\markpt{170.5}{51.5}
\markpt{170.5}{52}
\markpt{171}{26}
\markpt{171}{26.5}
\markpt{171}{48.5}
\markpt{171}{49}
\markpt{171}{49.5}
\markpt{171.5}{49}
\markpt{171.5}{49.5}
\markpt{171.5}{51.5}
\markpt{172}{30}
\markpt{172}{51}
\markpt{172}{52}
\markpt{172}{53}
\markpt{172.5}{49}
\markpt{172.5}{49.5}
\markpt{172.5}{50.5}
\markpt{172.5}{51}
\markpt{173}{29.5}
\markpt{173}{48.5}
\markpt{173}{49}
\markpt{173}{51}
\markpt{173}{51.5}
\markpt{173.5}{48}
\markpt{173.5}{48.5}
\markpt{173.5}{49}
\markpt{174}{48}
\markpt{174}{48.5}
\markpt{174}{49}
\markpt{174.5}{53}
\markpt{174.5}{54}
\markpt{175}{52}
\markpt{175}{52.5}
\markpt{175}{55}
\markpt{175.5}{52}
\markpt{176}{52}
\markpt{176}{52.5}
\color{evenred}
\markpt{43.5}{125}
\markpt{44}{123.5}
\markpt{44}{124}
\markpt{44}{124.5}
\markpt{44}{125.5}
\markpt{44}{126.5}
\markpt{44.5}{123}
\markpt{44.5}{123.5}
\markpt{44.5}{124}
\markpt{44.5}{124.5}
\markpt{44.5}{125}
\markpt{45}{123}
\markpt{45}{123.5}
\markpt{45}{124}
\markpt{45}{124.5}
\markpt{45}{125}
\markpt{45}{125.5}
\markpt{45.5}{123}
\markpt{45.5}{123.5}
\markpt{45.5}{124}
\markpt{45.5}{127}
\markpt{45.5}{127.5}
\markpt{45.5}{128.5}
\markpt{46}{108}
\markpt{46}{108.5}
\markpt{46}{109}
\markpt{46}{109.5}
\markpt{46}{110.5}
\markpt{46}{123}
\markpt{46}{123.5}
\markpt{46}{124}
\markpt{46}{126.5}
\markpt{46.5}{107.5}
\markpt{46.5}{108.5}
\markpt{46.5}{109}
\markpt{46.5}{126.5}
\markpt{47}{107.5}
\markpt{47}{108}
\markpt{47}{109}
\markpt{47}{109.5}
\markpt{47.5}{107.5}
\markpt{47.5}{127}
\markpt{47.5}{128}
\markpt{47.5}{128.5}
\markpt{48}{107.5}
\markpt{48}{108}
\markpt{48}{110.5}
\markpt{48}{111}
\markpt{48}{111.5}
\markpt{48}{112}
\markpt{48}{126.5}
\markpt{48}{130}
\markpt{48}{130.5}
\markpt{48.5}{110}
\markpt{48.5}{126.5}
\markpt{48.5}{127}
\markpt{48.5}{131}
\markpt{49}{110}
\markpt{49}{110.5}
\markpt{49}{129.5}
\markpt{49.5}{111}
\markpt{49.5}{111.5}
\markpt{49.5}{128}
\markpt{50}{110}
\markpt{50}{110.5}
\markpt{50}{112}
\markpt{50}{125.5}
\markpt{50}{126.5}
\markpt{50}{127.5}
\markpt{50}{128}
\markpt{50.5}{110}
\markpt{50.5}{110.5}
\markpt{50.5}{125}
\markpt{50.5}{125.5}
\markpt{50.5}{126}
\markpt{50.5}{126.5}
\markpt{50.5}{127}
\markpt{51}{110.5}
\markpt{51}{125}
\markpt{51}{125.5}
\markpt{51}{126}
\markpt{51}{126.5}
\markpt{51}{127}
\markpt{51}{128.5}
\markpt{51}{129}
\markpt{51}{129.5}
\markpt{51.5}{113}
\markpt{51.5}{121}
\markpt{51.5}{121.5}
\markpt{51.5}{122}
\markpt{51.5}{122.5}
\markpt{51.5}{123}
\markpt{51.5}{123.5}
\markpt{51.5}{124}
\markpt{51.5}{124.5}
\markpt{51.5}{125}
\markpt{51.5}{125.5}
\markpt{51.5}{126}
\markpt{51.5}{127}
\markpt{52}{121}
\markpt{52}{122}
\markpt{52}{122.5}
\markpt{52}{123}
\markpt{52}{123.5}
\markpt{52}{124}
\markpt{52}{124.5}
\markpt{52}{125}
\markpt{52}{125.5}
\markpt{52}{128}
\markpt{52}{128.5}
\markpt{52}{129.5}
\markpt{52}{130}
\markpt{52.5}{108.5}
\markpt{52.5}{109}
\markpt{52.5}{110}
\markpt{52.5}{110.5}
\markpt{52.5}{120}
\markpt{52.5}{120.5}
\markpt{52.5}{121}
\markpt{52.5}{121.5}
\markpt{52.5}{122}
\markpt{52.5}{122.5}
\markpt{52.5}{123}
\markpt{52.5}{123.5}
\markpt{52.5}{125}
\markpt{52.5}{126.5}
\markpt{52.5}{127}
\markpt{52.5}{127.5}
\markpt{52.5}{128}
\markpt{53}{108.5}
\markpt{53}{109.5}
\markpt{53}{110}
\markpt{53}{119}
\markpt{53}{119.5}
\markpt{53}{120.5}
\markpt{53}{121}
\markpt{53}{121.5}
\markpt{53}{122.5}
\markpt{53}{123}
\markpt{53}{123.5}
\markpt{53}{125}
\markpt{53}{125.5}
\markpt{53}{126}
\markpt{53}{126.5}
\markpt{53}{127.5}
\markpt{53}{128}
\markpt{53}{128.5}
\markpt{53}{129}
\markpt{53}{130}
\markpt{53.5}{104.5}
\markpt{53.5}{105}
\markpt{53.5}{106}
\markpt{53.5}{106.5}
\markpt{53.5}{107}
\markpt{53.5}{107.5}
\markpt{53.5}{108}
\markpt{53.5}{108.5}
\markpt{53.5}{109}
\markpt{53.5}{110.5}
\markpt{53.5}{111.5}
\markpt{53.5}{119}
\markpt{53.5}{119.5}
\markpt{53.5}{120}
\markpt{53.5}{121}
\markpt{53.5}{123}
\markpt{53.5}{123.5}
\markpt{53.5}{124.5}
\markpt{53.5}{125.5}
\markpt{53.5}{126}
\markpt{53.5}{128}
\markpt{53.5}{129.5}
\markpt{54}{104.5}
\markpt{54}{105}
\markpt{54}{106.5}
\markpt{54}{107}
\markpt{54}{107.5}
\markpt{54}{108}
\markpt{54}{108.5}
\markpt{54}{109}
\markpt{54}{119.5}
\markpt{54}{122.5}
\markpt{54}{123.5}
\markpt{54}{126}
\markpt{54}{126.5}
\markpt{54}{128}
\markpt{54}{128.5}
\markpt{54}{130}
\markpt{54.5}{103}
\markpt{54.5}{103.5}
\markpt{54.5}{104.5}
\markpt{54.5}{105}
\markpt{54.5}{106}
\markpt{54.5}{106.5}
\markpt{54.5}{107}
\markpt{54.5}{107.5}
\markpt{54.5}{108}
\markpt{54.5}{108.5}
\markpt{54.5}{109}
\markpt{54.5}{111.5}
\markpt{54.5}{112}
\markpt{54.5}{113.5}
\markpt{54.5}{122.5}
\markpt{54.5}{123.5}
\markpt{54.5}{124}
\markpt{54.5}{126.5}
\markpt{54.5}{127}
\markpt{54.5}{127.5}
\markpt{54.5}{128}
\markpt{55}{103}
\markpt{55}{104.5}
\markpt{55}{106}
\markpt{55}{106.5}
\markpt{55}{107}
\markpt{55}{109.5}
\markpt{55}{112}
\markpt{55}{124.5}
\markpt{55}{125}
\markpt{55}{125.5}
\markpt{55}{126}
\markpt{55}{126.5}
\markpt{55}{127.5}
\markpt{55}{128}
\markpt{55}{128.5}
\markpt{55}{131}
\markpt{55.5}{103}
\markpt{55.5}{103.5}
\markpt{55.5}{104.5}
\markpt{55.5}{106}
\markpt{55.5}{106.5}
\markpt{55.5}{107}
\markpt{55.5}{107.5}
\markpt{55.5}{108}
\markpt{55.5}{108.5}
\markpt{55.5}{109}
\markpt{55.5}{109.5}
\markpt{55.5}{110}
\markpt{55.5}{111.5}
\markpt{55.5}{123}
\markpt{55.5}{123.5}
\markpt{55.5}{124}
\markpt{55.5}{124.5}
\markpt{55.5}{125.5}
\markpt{55.5}{126}
\markpt{55.5}{131}
\markpt{56}{109.5}
\markpt{56}{111.5}
\markpt{56}{113}
\markpt{56}{122.5}
\markpt{56}{123.5}
\markpt{56}{124}
\markpt{56}{126}
\markpt{56}{126.5}
\markpt{56.5}{106}
\markpt{56.5}{107.5}
\markpt{56.5}{109.5}
\markpt{56.5}{110}
\markpt{56.5}{111.5}
\markpt{56.5}{113.5}
\markpt{56.5}{122.5}
\markpt{56.5}{124}
\markpt{56.5}{129}
\markpt{57}{111.5}
\markpt{57}{112}
\markpt{57}{125}
\markpt{57}{125.5}
\markpt{57}{127}
\markpt{57}{129.5}
\markpt{57.5}{106}
\markpt{57.5}{107}
\markpt{57.5}{107.5}
\markpt{57.5}{108.5}
\markpt{57.5}{109}
\markpt{57.5}{109.5}
\markpt{57.5}{124}
\markpt{57.5}{124.5}
\markpt{57.5}{125.5}
\markpt{57.5}{126}
\markpt{58}{109.5}
\markpt{58}{110}
\markpt{58}{114.5}
\markpt{58}{121.5}
\markpt{58}{122}
\markpt{58}{122.5}
\markpt{58}{123}
\markpt{58}{123.5}
\markpt{58}{124}
\markpt{58}{124.5}
\markpt{58}{125}
\markpt{58}{125.5}
\markpt{58}{126}
\markpt{58}{126.5}
\markpt{58.5}{105.5}
\markpt{58.5}{106}
\markpt{58.5}{107.5}
\markpt{58.5}{120.5}
\markpt{58.5}{121}
\markpt{58.5}{122}
\markpt{58.5}{122.5}
\markpt{58.5}{123}
\markpt{58.5}{124}
\markpt{58.5}{124.5}
\markpt{58.5}{125}
\markpt{58.5}{125.5}
\markpt{58.5}{126}
\markpt{58.5}{126.5}
\markpt{59}{112.5}
\markpt{59}{120.5}
\markpt{59}{121}
\markpt{59}{121.5}
\markpt{59}{122}
\markpt{59}{122.5}
\markpt{59}{123}
\markpt{59}{124}
\markpt{59}{124.5}
\markpt{59}{125}
\markpt{59}{126.5}
\markpt{59}{127.5}
\markpt{59.5}{107.5}
\markpt{59.5}{110}
\markpt{59.5}{119}
\markpt{59.5}{120}
\markpt{59.5}{121}
\markpt{59.5}{122.5}
\markpt{59.5}{123}
\markpt{59.5}{124}
\markpt{59.5}{124.5}
\markpt{59.5}{125}
\markpt{59.5}{126.5}
\markpt{59.5}{127.5}
\markpt{59.5}{128}
\markpt{59.5}{129}
\markpt{60}{104}
\markpt{60}{105.5}
\markpt{60}{106}
\markpt{60}{107}
\markpt{60}{107.5}
\markpt{60}{108}
\markpt{60}{109}
\markpt{60}{109.5}
\markpt{60}{118.5}
\markpt{60}{119}
\markpt{60}{119.5}
\markpt{60}{120.5}
\markpt{60}{121}
\markpt{60}{121.5}
\markpt{60}{122.5}
\markpt{60}{124}
\markpt{60}{124.5}
\markpt{60}{125}
\markpt{60}{125.5}
\markpt{60}{126}
\markpt{60}{127.5}
\markpt{60}{128}
\markpt{60}{129.5}
\markpt{60.5}{105.5}
\markpt{60.5}{107.5}
\markpt{60.5}{108}
\markpt{60.5}{109.5}
\markpt{60.5}{117}
\markpt{60.5}{117.5}
\markpt{60.5}{118}
\markpt{60.5}{118.5}
\markpt{60.5}{119}
\markpt{60.5}{120.5}
\markpt{60.5}{121}
\markpt{60.5}{121.5}
\markpt{60.5}{125}
\markpt{60.5}{128}
\markpt{61}{104}
\markpt{61}{104.5}
\markpt{61}{105.5}
\markpt{61}{106}
\markpt{61}{107}
\markpt{61}{107.5}
\markpt{61}{108}
\markpt{61}{108.5}
\markpt{61}{109.5}
\markpt{61}{110}
\markpt{61}{116.5}
\markpt{61}{118.5}
\markpt{61}{119}
\markpt{61}{124}
\markpt{61}{125}
\markpt{61}{125.5}
\markpt{61}{127.5}
\markpt{61.5}{102}
\markpt{61.5}{104}
\markpt{61.5}{105.5}
\markpt{61.5}{108}
\markpt{61.5}{116.5}
\markpt{61.5}{117}
\markpt{61.5}{119}
\markpt{61.5}{119.5}
\markpt{61.5}{121.5}
\markpt{61.5}{122}
\markpt{61.5}{126}
\markpt{61.5}{126.5}
\markpt{61.5}{127.5}
\markpt{61.5}{128}
\markpt{61.5}{128.5}
\markpt{61.5}{129}
\markpt{61.5}{129.5}
\markpt{62}{99.5}
\markpt{62}{100}
\markpt{62}{100.5}
\markpt{62}{101}
\markpt{62}{102.5}
\markpt{62}{103.5}
\markpt{62}{104}
\markpt{62}{104.5}
\markpt{62}{105.5}
\markpt{62}{106}
\markpt{62}{108}
\markpt{62}{108.5}
\markpt{62}{111}
\markpt{62}{122}
\markpt{62}{124}
\markpt{62}{125.5}
\markpt{62}{127.5}
\markpt{62}{128}
\markpt{62.5}{99.5}
\markpt{62.5}{101.5}
\markpt{62.5}{102}
\markpt{62.5}{104}
\markpt{62.5}{110.5}
\markpt{62.5}{111}
\markpt{62.5}{119.5}
\markpt{62.5}{120}
\markpt{62.5}{122}
\markpt{62.5}{125}
\markpt{62.5}{128}
\markpt{63}{99.5}
\markpt{63}{100}
\markpt{63}{102}
\markpt{63}{102.5}
\markpt{63}{107}
\markpt{63}{108.5}
\markpt{63}{111}
\markpt{63}{121}
\markpt{63}{124}
\markpt{63}{125}
\markpt{63}{125.5}
\markpt{63}{128.5}
\markpt{63}{145.5}
\markpt{63}{146}
\markpt{63}{146.5}
\markpt{63}{147.5}
\markpt{63.5}{121.5}
\markpt{63.5}{122}
\markpt{63.5}{128.5}
\markpt{63.5}{131}
\markpt{63.5}{144.5}
\markpt{63.5}{145.5}
\markpt{63.5}{146}
\markpt{63.5}{149}
\markpt{63.5}{149.5}
\markpt{63.5}{150.5}
\markpt{64}{103}
\markpt{64}{105}
\markpt{64}{108.5}
\markpt{64}{110.5}
\markpt{64}{111}
\markpt{64}{122}
\markpt{64}{127}
\markpt{64}{144}
\markpt{64}{144.5}
\markpt{64}{145}
\markpt{64}{145.5}
\markpt{64}{146}
\markpt{64}{146.5}
\markpt{64}{149}
\markpt{64.5}{110.5}
\markpt{64.5}{119.5}
\markpt{64.5}{120}
\markpt{64.5}{122}
\markpt{64.5}{144}
\markpt{64.5}{144.5}
\markpt{64.5}{148}
\markpt{64.5}{149}
\markpt{64.5}{149.5}
\markpt{65}{107}
\markpt{65}{108.5}
\markpt{65}{111}
\markpt{65}{144}
\markpt{65}{144.5}
\markpt{65}{145}
\markpt{65}{147.5}
\markpt{65}{149.5}
\markpt{65.5}{105}
\markpt{65.5}{122.5}
\markpt{65.5}{144}
\markpt{65.5}{144.5}
\markpt{65.5}{145}
\markpt{65.5}{147.5}
\markpt{65.5}{149}
\markpt{65.5}{150}
\markpt{65.5}{150.5}
\markpt{66}{102.5}
\markpt{66}{105}
\markpt{66}{118.5}
\markpt{66}{119}
\markpt{66}{127.5}
\markpt{66}{128.5}
\markpt{66}{129}
\markpt{66}{129.5}
\markpt{66}{130}
\markpt{66}{147.5}
\markpt{66}{148}
\markpt{66}{148.5}
\markpt{66}{149.5}
\markpt{66.5}{120}
\markpt{66.5}{121.5}
\markpt{66.5}{122}
\markpt{66.5}{127}
\markpt{66.5}{127.5}
\markpt{66.5}{128}
\markpt{66.5}{129}
\markpt{66.5}{148}
\markpt{66.5}{149}
\markpt{67}{118}
\markpt{67}{118.5}
\markpt{67}{119.5}
\markpt{67}{120.5}
\markpt{67}{121}
\markpt{67}{122}
\markpt{67}{122.5}
\markpt{67}{126.5}
\markpt{67}{127}
\markpt{67}{127.5}
\markpt{67}{128}
\markpt{67}{128.5}
\markpt{67}{129}
\markpt{67}{131.5}
\markpt{67}{132}
\markpt{67}{147.5}
\markpt{67}{149.5}
\markpt{67.5}{118}
\markpt{67.5}{120}
\markpt{67.5}{120.5}
\markpt{67.5}{126.5}
\markpt{67.5}{127}
\markpt{67.5}{127.5}
\markpt{67.5}{129}
\markpt{67.5}{147.5}
\markpt{67.5}{151}
\markpt{67.5}{152}
\markpt{67.5}{152.5}
\markpt{68}{101}
\markpt{68}{103}
\markpt{68}{118}
\markpt{68}{118.5}
\markpt{68}{120.5}
\markpt{68}{121}
\markpt{68}{123.5}
\markpt{68}{127}
\markpt{68}{127.5}
\markpt{68}{130.5}
\markpt{68}{131.5}
\markpt{68}{132}
\markpt{68}{147.5}
\markpt{68}{148}
\markpt{68}{150.5}
\markpt{68.5}{118}
\markpt{68.5}{118.5}
\markpt{68.5}{123.5}
\markpt{68.5}{127}
\markpt{68.5}{127.5}
\markpt{68.5}{130}
\markpt{68.5}{147.5}
\markpt{68.5}{149}
\markpt{68.5}{150.5}
\markpt{68.5}{151}
\markpt{69}{101}
\markpt{69}{103}
\markpt{69}{103.5}
\markpt{69}{121}
\markpt{69}{123.5}
\markpt{69}{130}
\markpt{69}{130.5}
\markpt{69}{131.5}
\markpt{69}{132}
\markpt{69}{146.5}
\markpt{69}{147}
\markpt{69}{148}
\markpt{69}{148.5}
\markpt{69.5}{103}
\markpt{69.5}{146}
\markpt{69.5}{147}
\markpt{69.5}{147.5}
\markpt{69.5}{148}
\markpt{69.5}{148.5}
\markpt{69.5}{149.5}
\markpt{70}{100.5}
\markpt{70}{101}
\markpt{70}{103}
\markpt{70}{103.5}
\markpt{70}{121}
\markpt{70}{123.5}
\markpt{70}{130.5}
\markpt{70}{131.5}
\markpt{70}{132}
\markpt{70}{146}
\markpt{70}{146.5}
\markpt{70}{147.5}
\markpt{70}{148}
\markpt{70.5}{123.5}
\markpt{70.5}{130}
\markpt{70.5}{146}
\markpt{70.5}{146.5}
\markpt{70.5}{147}
\markpt{70.5}{147.5}
\markpt{70.5}{148}
\markpt{70.5}{150}
\markpt{70.5}{150.5}
\markpt{70.5}{151.5}
\markpt{71}{104}
\markpt{71}{121}
\markpt{71}{123.5}
\markpt{71}{130}
\markpt{71}{130.5}
\markpt{71}{133.5}
\markpt{71}{146}
\markpt{71}{146.5}
\markpt{71}{147}
\markpt{71}{147.5}
\markpt{71}{148}
\markpt{71}{148.5}
\markpt{71}{149}
\markpt{71.5}{130.5}
\markpt{71.5}{142}
\markpt{71.5}{142.5}
\markpt{71.5}{143.5}
\markpt{71.5}{146}
\markpt{71.5}{146.5}
\markpt{71.5}{149}
\markpt{71.5}{149.5}
\markpt{71.5}{150}
\markpt{71.5}{151}
\markpt{71.5}{151.5}
\markpt{72}{129}
\markpt{72}{130}
\markpt{72}{130.5}
\markpt{72}{133.5}
\markpt{72}{140.5}
\markpt{72}{141.5}
\markpt{72}{142}
\markpt{72}{146}
\markpt{72}{146.5}
\markpt{72}{147}
\markpt{72}{149.5}
\markpt{72.5}{128.5}
\markpt{72.5}{140}
\markpt{72.5}{140.5}
\markpt{72.5}{141}
\markpt{72.5}{141.5}
\markpt{72.5}{142}
\markpt{72.5}{149.5}
\markpt{72.5}{150}
\markpt{72.5}{151}
\markpt{72.5}{151.5}
\markpt{73}{104}
\markpt{73}{129}
\markpt{73}{130}
\markpt{73}{130.5}
\markpt{73}{131}
\markpt{73}{132}
\markpt{73}{140}
\markpt{73}{140.5}
\markpt{73}{142}
\markpt{73}{142.5}
\markpt{73}{149.5}
\markpt{73}{150}
\markpt{73}{151.5}
\markpt{73.5}{128.5}
\markpt{73.5}{130.5}
\markpt{73.5}{140}
\markpt{73.5}{140.5}
\markpt{73.5}{144}
\markpt{73.5}{145}
\markpt{73.5}{145.5}
\markpt{73.5}{149.5}
\markpt{73.5}{150}
\markpt{73.5}{151}
\markpt{73.5}{151.5}
\markpt{73.5}{152}
\markpt{74}{128.5}
\markpt{74}{129}
\markpt{74}{129.5}
\markpt{74}{130}
\markpt{74}{131}
\markpt{74}{132}
\markpt{74}{140}
\markpt{74}{140.5}
\markpt{74}{141}
\markpt{74}{143.5}
\markpt{74}{149.5}
\markpt{74}{150}
\markpt{74.5}{123}
\markpt{74.5}{124}
\markpt{74.5}{128.5}
\markpt{74.5}{129}
\markpt{74.5}{143.5}
\markpt{74.5}{144}
\markpt{74.5}{149.5}
\markpt{74.5}{150}
\markpt{74.5}{153}
\markpt{75}{122.5}
\markpt{75}{124.5}
\markpt{75}{128.5}
\markpt{75}{129}
\markpt{75}{132}
\markpt{75}{132.5}
\markpt{75}{133.5}
\markpt{75}{134}
\markpt{75}{149.5}
\markpt{75}{150}
\markpt{75.5}{122.5}
\markpt{75.5}{123}
\markpt{75.5}{123.5}
\markpt{75.5}{124}
\markpt{75.5}{131.5}
\markpt{75.5}{132}
\markpt{75.5}{144}
\markpt{75.5}{145}
\markpt{75.5}{145.5}
\markpt{75.5}{153}
\markpt{75.5}{153.5}
\markpt{76}{122.5}
\markpt{76}{124.5}
\markpt{76}{125}
\markpt{76}{132}
\markpt{76}{143.5}
\markpt{76.5}{122.5}
\markpt{76.5}{123}
\markpt{76.5}{126}
\markpt{76.5}{143.5}
\markpt{76.5}{144}
\markpt{77}{123}
\markpt{77}{132}
\markpt{77}{132.5}
\markpt{77}{133.5}
\markpt{77}{134}
\markpt{77}{143.5}
\markpt{77}{144}
\markpt{77.5}{126}
\markpt{77.5}{132}
\markpt{77.5}{147}
\markpt{78}{131.5}
\markpt{78}{132}
\markpt{78}{135}
\markpt{78.5}{126}
\markpt{78.5}{142.5}
\markpt{78.5}{143.5}
\markpt{79}{128}
\markpt{79}{135.5}
\markpt{79}{142}
\markpt{79}{142.5}
\markpt{79}{144}
\markpt{79.5}{126}
\markpt{79.5}{142}
\markpt{79.5}{142.5}
\markpt{79.5}{143}
\markpt{79.5}{143.5}
\markpt{79.5}{144}
\markpt{79.5}{144.5}
\markpt{80}{126}
\markpt{80}{142}
\markpt{80}{142.5}
\markpt{80}{144}
\markpt{80}{144.5}
\markpt{80.5}{129}
\markpt{80.5}{142}
\markpt{80.5}{142.5}
\markpt{80.5}{145.5}
\markpt{80.5}{146}
\markpt{80.5}{147}
\markpt{80.5}{147.5}
\markpt{81}{142}
\markpt{81}{142.5}
\markpt{81.5}{124.5}
\markpt{81.5}{125.5}
\markpt{81.5}{145.5}
\markpt{81.5}{146}
\markpt{82}{124.5}
\markpt{82}{126}
\markpt{82.5}{124.5}
\markpt{82.5}{125}
\markpt{82.5}{125.5}
\markpt{82.5}{145.5}
\markpt{82.5}{146}
\markpt{82.5}{147}
\markpt{82.5}{147.5}
\markpt{83}{124}
\markpt{83}{124.5}
\markpt{83}{126.5}
\markpt{83}{145.5}
\markpt{83.5}{124}
\markpt{83.5}{124.5}
\markpt{83.5}{127.5}
\markpt{83.5}{146}
\markpt{84}{124}
\markpt{84}{124.5}
\markpt{84}{145.5}
\markpt{84.5}{127.5}
\markpt{84.5}{149}
\markpt{86}{127.5}
\markpt{87}{127.5}
\markpt{88}{138.5}
\markpt{88.5}{138}
\markpt{89}{136.5}
\markpt{89.5}{135}
\markpt{89.5}{136}
\markpt{89.5}{137}
\markpt{89.5}{138}
\markpt{90}{135}
\markpt{90}{136}
\markpt{90}{136.5}
\markpt{90}{140}
\markpt{90.5}{134.5}
\markpt{90.5}{135}
\markpt{90.5}{135.5}
\markpt{90.5}{136}
\markpt{90.5}{136.5}
\markpt{90.5}{137}
\markpt{90.5}{138.5}
\markpt{90.5}{139}
\markpt{90.5}{140.5}
\markpt{90.5}{141.5}
\markpt{91}{118.5}
\markpt{91}{119.5}
\markpt{91}{134}
\markpt{91}{134.5}
\markpt{91}{135}
\markpt{91}{136.5}
\markpt{91}{137}
\markpt{91}{138}
\markpt{91}{139}
\markpt{91}{140}
\markpt{91.5}{134}
\markpt{91.5}{134.5}
\markpt{91.5}{135}
\markpt{91.5}{138.5}
\markpt{91.5}{139.5}
\markpt{91.5}{140}
\markpt{92}{116.5}
\markpt{92}{117}
\markpt{92}{117.5}
\markpt{92}{118}
\markpt{92}{118.5}
\markpt{92}{119.5}
\markpt{92}{134.5}
\markpt{92}{135}
\markpt{92}{138}
\markpt{92.5}{116}
\markpt{92.5}{116.5}
\markpt{92.5}{117}
\markpt{92.5}{117.5}
\markpt{92.5}{118}
\markpt{92.5}{138}
\markpt{92.5}{138.5}
\markpt{92.5}{140}
\markpt{92.5}{140.5}
\markpt{92.5}{141.5}
\markpt{93}{115.5}
\markpt{93}{116}
\markpt{93}{116.5}
\markpt{93}{117}
\markpt{93}{117.5}
\markpt{93}{118}
\markpt{93}{118.5}
\markpt{93}{120}
\markpt{93}{121}
\markpt{93}{121.5}
\markpt{93}{138.5}
\markpt{93}{139}
\markpt{93}{139.5}
\markpt{93}{140}
\markpt{93.5}{115.5}
\markpt{93.5}{116}
\markpt{93.5}{118}
\markpt{93.5}{118.5}
\markpt{93.5}{119.5}
\markpt{93.5}{137.5}
\markpt{93.5}{138}
\markpt{93.5}{138.5}
\markpt{93.5}{139}
\markpt{93.5}{139.5}
\markpt{93.5}{140}
\markpt{94}{115.5}
\markpt{94}{116}
\markpt{94}{116.5}
\markpt{94}{119.5}
\markpt{94}{120}
\markpt{94}{121}
\markpt{94}{138}
\markpt{94}{140}
\markpt{94}{140.5}
\markpt{94.5}{119}
\markpt{94.5}{119.5}
\markpt{94.5}{121.5}
\markpt{94.5}{138}
\markpt{94.5}{138.5}
\markpt{94.5}{142}
\markpt{94.5}{143}
\markpt{94.5}{143.5}
\markpt{95}{119}
\markpt{95}{119.5}
\markpt{95}{120}
\markpt{95}{121}
\markpt{95}{138}
\markpt{95}{138.5}
\markpt{95}{141.5}
\markpt{95.5}{119}
\markpt{95.5}{119.5}
\markpt{95.5}{121.5}
\markpt{95.5}{141}
\markpt{95.5}{141.5}
\markpt{95.5}{142}
\markpt{96}{120}
\markpt{96}{121}
\markpt{96}{141.5}
\markpt{96.5}{119}
\markpt{96.5}{119.5}
\markpt{96.5}{121.5}
\markpt{97}{119}
\markpt{97}{136}
\markpt{97.5}{119}
\markpt{97.5}{119.5}
\markpt{97.5}{122.5}
\markpt{97.5}{134.5}
\markpt{97.5}{135}
\markpt{97.5}{135.5}
\markpt{97.5}{136.5}
\markpt{97.5}{137.5}
\markpt{98}{133.5}
\markpt{98}{134}
\markpt{98}{135}
\markpt{98}{135.5}
\markpt{98}{136}
\markpt{98}{137}
\markpt{98}{138}
\markpt{98.5}{123}
\markpt{98.5}{132}
\markpt{98.5}{132.5}
\markpt{98.5}{133}
\markpt{98.5}{133.5}
\markpt{98.5}{134}
\markpt{98.5}{134.5}
\markpt{98.5}{135}
\markpt{98.5}{135.5}
\markpt{98.5}{136}
\markpt{99}{130}
\markpt{99}{130.5}
\markpt{99}{131}
\markpt{99}{131.5}
\markpt{99}{132}
\markpt{99}{132.5}
\markpt{99}{133.5}
\markpt{99}{134}
\markpt{99}{134.5}
\markpt{99}{135}
\markpt{99}{135.5}
\markpt{99}{136}
\markpt{99.5}{129.5}
\markpt{99.5}{130}
\markpt{99.5}{130.5}
\markpt{99.5}{131}
\markpt{99.5}{131.5}
\markpt{99.5}{132}
\markpt{99.5}{132.5}
\markpt{99.5}{133}
\markpt{99.5}{133.5}
\markpt{99.5}{134}
\markpt{99.5}{134.5}
\markpt{99.5}{135}
\markpt{99.5}{135.5}
\markpt{99.5}{136}
\markpt{99.5}{136.5}
\markpt{99.5}{138}
\markpt{99.5}{138.5}
\markpt{99.5}{139}
\markpt{99.5}{139.5}
\markpt{100}{115}
\markpt{100}{115.5}
\markpt{100}{116.5}
\markpt{100}{117}
\markpt{100}{129.5}
\markpt{100}{130}
\markpt{100}{131}
\markpt{100}{131.5}
\markpt{100}{132}
\markpt{100}{132.5}
\markpt{100}{133.5}
\markpt{100}{134}
\markpt{100}{134.5}
\markpt{100}{137}
\markpt{100}{137.5}
\markpt{100}{138.5}
\markpt{100}{139}
\markpt{100}{139.5}
\markpt{100.5}{111.5}
\markpt{100.5}{112.5}
\markpt{100.5}{113}
\markpt{100.5}{114}
\markpt{100.5}{114.5}
\markpt{100.5}{115}
\markpt{100.5}{116}
\markpt{100.5}{117}
\markpt{100.5}{118}
\markpt{100.5}{118.5}
\markpt{100.5}{129.5}
\markpt{100.5}{130}
\markpt{100.5}{130.5}
\markpt{100.5}{131}
\markpt{100.5}{131.5}
\markpt{100.5}{132}
\markpt{100.5}{134}
\markpt{100.5}{134.5}
\markpt{100.5}{135}
\markpt{100.5}{135.5}
\markpt{100.5}{136.5}
\markpt{100.5}{137}
\markpt{100.5}{137.5}
\markpt{100.5}{140}
\markpt{101}{111}
\markpt{101}{112.5}
\markpt{101}{113}
\markpt{101}{113.5}
\markpt{101}{114}
\markpt{101}{114.5}
\markpt{101}{115}
\markpt{101}{115.5}
\markpt{101}{116}
\markpt{101}{116.5}
\markpt{101}{117}
\markpt{101}{117.5}
\markpt{101}{129.5}
\markpt{101}{130}
\markpt{101}{130.5}
\markpt{101}{131.5}
\markpt{101}{132}
\markpt{101}{133}
\markpt{101}{133.5}
\markpt{101}{135}
\markpt{101}{135.5}
\markpt{101}{137}
\markpt{101}{137.5}
\markpt{101.5}{111}
\markpt{101.5}{111.5}
\markpt{101.5}{112}
\markpt{101.5}{112.5}
\markpt{101.5}{113}
\markpt{101.5}{113.5}
\markpt{101.5}{114}
\markpt{101.5}{114.5}
\markpt{101.5}{115}
\markpt{101.5}{115.5}
\markpt{101.5}{116}
\markpt{101.5}{117}
\markpt{101.5}{133}
\markpt{101.5}{133.5}
\markpt{101.5}{135}
\markpt{101.5}{135.5}
\markpt{101.5}{137}
\markpt{101.5}{137.5}
\markpt{101.5}{138}
\markpt{101.5}{138.5}
\markpt{101.5}{139}
\markpt{102}{110.5}
\markpt{102}{111}
\markpt{102}{111.5}
\markpt{102}{112}
\markpt{102}{112.5}
\markpt{102}{113}
\markpt{102}{114.5}
\markpt{102}{115}
\markpt{102}{115.5}
\markpt{102}{117.5}
\markpt{102}{118.5}
\markpt{102}{119.5}
\markpt{102}{133.5}
\markpt{102}{135}
\markpt{102}{137.5}
\markpt{102}{138}
\markpt{102}{139}
\markpt{102}{139.5}
\markpt{102.5}{110.5}
\markpt{102.5}{111}
\markpt{102.5}{112.5}
\markpt{102.5}{114.5}
\markpt{102.5}{115}
\markpt{102.5}{115.5}
\markpt{102.5}{118.5}
\markpt{102.5}{119}
\markpt{102.5}{120}
\markpt{102.5}{120.5}
\markpt{102.5}{135.5}
\markpt{102.5}{136.5}
\markpt{102.5}{137}
\markpt{102.5}{137.5}
\markpt{102.5}{138.5}
\markpt{102.5}{139.5}
\markpt{102.5}{140}
\markpt{103}{111}
\markpt{103}{111.5}
\markpt{103}{112.5}
\markpt{103}{113}
\markpt{103}{114.5}
\markpt{103}{115}
\markpt{103}{115.5}
\markpt{103}{116}
\markpt{103}{116.5}
\markpt{103}{117.5}
\markpt{103}{118}
\markpt{103}{118.5}
\markpt{103}{119}
\markpt{103}{120.5}
\markpt{103}{134}
\markpt{103}{135}
\markpt{103}{135.5}
\markpt{103}{137}
\markpt{103}{137.5}
\markpt{103}{138}
\markpt{103.5}{115.5}
\markpt{103.5}{118.5}
\markpt{103.5}{133.5}
\markpt{103.5}{135}
\markpt{103.5}{137.5}
\markpt{103.5}{138}
\markpt{103.5}{139}
\markpt{103.5}{140}
\markpt{103.5}{143.5}
\markpt{104}{114}
\markpt{104}{114.5}
\markpt{104}{115.5}
\markpt{104}{116}
\markpt{104}{118}
\markpt{104}{119}
\markpt{104}{119.5}
\markpt{104}{133}
\markpt{104}{133.5}
\markpt{104}{134}
\markpt{104}{135}
\markpt{104}{135.5}
\markpt{104}{138}
\markpt{104}{138.5}
\markpt{104}{140.5}
\markpt{104}{141}
\markpt{104.5}{118}
\markpt{104.5}{118.5}
\markpt{104.5}{120.5}
\markpt{104.5}{141.5}
\markpt{105}{114.5}
\markpt{105}{115.5}
\markpt{105}{116}
\markpt{105}{116.5}
\markpt{105}{117.5}
\markpt{105}{118.5}
\markpt{105}{119}
\markpt{105}{120}
\markpt{105}{120.5}
\markpt{105}{137}
\markpt{105}{138.5}
\markpt{105.5}{115.5}
\markpt{105.5}{116.5}
\markpt{105.5}{118}
\markpt{105.5}{118.5}
\markpt{106}{115.5}
\markpt{106}{116}
\markpt{106}{118}
\markpt{106}{118.5}
\markpt{106}{119}
\markpt{106.5}{114}
\markpt{106.5}{114.5}
\markpt{106.5}{115.5}
\markpt{106.5}{116}
\markpt{106.5}{119}
\markpt{106.5}{121.5}
\markpt{107.5}{117.5}
\markpt{107.5}{119}
\markpt{107.5}{122}
\markpt{107.5}{128.5}
\markpt{107.5}{129.5}
\markpt{107.5}{130}
\markpt{107.5}{130.5}
\markpt{107.5}{133}
\markpt{108}{127}
\markpt{108}{128}
\markpt{108}{128.5}
\markpt{108}{129}
\markpt{108}{129.5}
\markpt{108}{130.5}
\markpt{108}{131}
\markpt{108}{131.5}
\markpt{108.5}{127}
\markpt{108.5}{127.5}
\markpt{108.5}{128}
\markpt{108.5}{128.5}
\markpt{108.5}{129}
\markpt{108.5}{130}
\markpt{108.5}{130.5}
\markpt{108.5}{131}
\markpt{108.5}{131.5}
\markpt{109}{126.5}
\markpt{109}{128.5}
\markpt{109}{129}
\markpt{109}{129.5}
\markpt{109}{131.5}
\markpt{109.5}{108}
\markpt{109.5}{108.5}
\markpt{109.5}{126}
\markpt{109.5}{126.5}
\markpt{109.5}{129}
\markpt{109.5}{129.5}
\markpt{109.5}{130}
\markpt{109.5}{130.5}
\markpt{109.5}{131.5}
\markpt{109.5}{133.5}
\markpt{109.5}{134.5}
\markpt{110}{109.5}
\markpt{110}{110}
\markpt{110}{111}
\markpt{110}{112}
\markpt{110}{126.5}
\markpt{110}{127}
\markpt{110}{129}
\markpt{110}{129.5}
\markpt{110}{130}
\markpt{110}{132.5}
\markpt{110}{133}
\markpt{110}{135}
\markpt{110}{162.5}
\markpt{110.5}{107}
\markpt{110.5}{107.5}
\markpt{110.5}{108.5}
\markpt{110.5}{109.5}
\markpt{110.5}{110}
\markpt{110.5}{110.5}
\markpt{110.5}{111.5}
\markpt{110.5}{130}
\markpt{110.5}{133}
\markpt{110.5}{160.5}
\markpt{111}{107}
\markpt{111}{109}
\markpt{111}{109.5}
\markpt{111}{110}
\markpt{111}{112}
\markpt{111}{130}
\markpt{111}{130.5}
\markpt{111}{133}
\markpt{111}{160}
\markpt{111}{161}
\markpt{111}{162}
\markpt{111.5}{107}
\markpt{111.5}{107.5}
\markpt{111.5}{109.5}
\markpt{111.5}{110}
\markpt{111.5}{159.5}
\markpt{111.5}{160.5}
\markpt{111.5}{161}
\markpt{111.5}{161.5}
\markpt{111.5}{162}
\markpt{111.5}{162.5}
\markpt{112}{107}
\markpt{112}{107.5}
\markpt{112}{110}
\markpt{112}{110.5}
\markpt{112}{113}
\markpt{112}{113.5}
\markpt{112}{130.5}
\markpt{112}{131.5}
\markpt{112}{133.5}
\markpt{112}{134.5}
\markpt{112}{135}
\markpt{112}{159}
\markpt{112}{160}
\markpt{112}{160.5}
\markpt{112}{161}
\markpt{112}{164.5}
\markpt{112.5}{113}
\markpt{112.5}{130}
\markpt{112.5}{132.5}
\markpt{112.5}{133}
\markpt{112.5}{158.5}
\markpt{112.5}{159}
\markpt{112.5}{160}
\markpt{112.5}{160.5}
\markpt{112.5}{163.5}
\markpt{112.5}{165}
\markpt{112.5}{166}
\markpt{113}{110.5}
\markpt{113}{113.5}
\markpt{113}{130}
\markpt{113}{130.5}
\markpt{113}{133}
\markpt{113}{158.5}
\markpt{113}{159}
\markpt{113}{159.5}
\markpt{113}{160}
\markpt{113}{160.5}
\markpt{113}{161}
\markpt{113}{161.5}
\markpt{113}{162.5}
\markpt{113}{163.5}
\markpt{113}{164.5}
\markpt{113.5}{130}
\markpt{113.5}{136}
\markpt{113.5}{158.5}
\markpt{113.5}{159}
\markpt{113.5}{162}
\markpt{113.5}{162.5}
\markpt{113.5}{163}
\markpt{113.5}{163.5}
\markpt{113.5}{164}
\markpt{113.5}{164.5}
\markpt{113.5}{165}
\markpt{114}{110.5}
\markpt{114}{113.5}
\markpt{114}{136.5}
\markpt{114}{140.5}
\markpt{114}{142.5}
\markpt{114}{158.5}
\markpt{114}{159}
\markpt{114}{159.5}
\markpt{114}{162}
\markpt{114}{162.5}
\markpt{114}{163}
\markpt{114}{164.5}
\markpt{114}{165}
\markpt{114.5}{113}
\markpt{114.5}{134}
\markpt{114.5}{139}
\markpt{114.5}{140}
\markpt{114.5}{141.5}
\markpt{114.5}{158.5}
\markpt{114.5}{159}
\markpt{114.5}{159.5}
\markpt{114.5}{162}
\markpt{114.5}{162.5}
\markpt{114.5}{164.5}
\markpt{114.5}{166}
\markpt{115}{140}
\markpt{115}{140.5}
\markpt{115}{141}
\markpt{115}{162.5}
\markpt{115}{163}
\markpt{115}{164}
\markpt{115}{165}
\markpt{115.5}{110}
\markpt{115.5}{110.5}
\markpt{115.5}{113.5}
\markpt{115.5}{139}
\markpt{115.5}{139.5}
\markpt{115.5}{140}
\markpt{115.5}{140.5}
\markpt{115.5}{141}
\markpt{115.5}{141.5}
\markpt{115.5}{142.5}
\markpt{115.5}{163}
\markpt{115.5}{163.5}
\markpt{115.5}{164}
\markpt{115.5}{164.5}
\markpt{116}{138.5}
\markpt{116}{139}
\markpt{116}{140}
\markpt{116}{141}
\markpt{116}{162}
\markpt{116}{162.5}
\markpt{116}{163}
\markpt{116}{163.5}
\markpt{116}{164}
\markpt{116}{164.5}
\markpt{116}{165}
\markpt{116.5}{138.5}
\markpt{116.5}{139}
\markpt{116.5}{139.5}
\markpt{116.5}{140}
\markpt{116.5}{140.5}
\markpt{116.5}{141}
\markpt{116.5}{141.5}
\markpt{116.5}{143}
\markpt{116.5}{144}
\markpt{116.5}{144.5}
\markpt{116.5}{162}
\markpt{116.5}{162.5}
\markpt{116.5}{165}
\markpt{116.5}{168}
\markpt{117}{138.5}
\markpt{117}{139}
\markpt{117}{141}
\markpt{117}{141.5}
\markpt{117}{142}
\markpt{117}{142.5}
\markpt{117}{162}
\markpt{117}{162.5}
\markpt{117}{167}
\markpt{117}{168.5}
\markpt{117.5}{138.5}
\markpt{117.5}{139}
\markpt{117.5}{139.5}
\markpt{117.5}{142}
\markpt{117.5}{142.5}
\markpt{117.5}{143}
\markpt{117.5}{144}
\markpt{117.5}{144.5}
\markpt{117.5}{162}
\markpt{117.5}{162.5}
\markpt{117.5}{163}
\markpt{117.5}{166}
\markpt{118}{138.5}
\markpt{118}{139}
\markpt{118}{139.5}
\markpt{118}{142.5}
\markpt{118}{166}
\markpt{118}{166.5}
\markpt{118.5}{142}
\markpt{118.5}{142.5}
\markpt{118.5}{143}
\markpt{118.5}{144}
\markpt{118.5}{146}
\markpt{118.5}{166.5}
\markpt{119}{142.5}
\markpt{119}{143}
\markpt{119}{144.5}
\markpt{119.5}{142}
\markpt{120}{142}
\markpt{120}{142.5}
\markpt{120}{143}
\markpt{120}{144}
\markpt{120}{145}
\markpt{120.5}{142.5}
\markpt{120.5}{147.5}
\markpt{121}{142.5}
\markpt{121}{143}
\markpt{121}{146}
\markpt{121}{146.5}
\markpt{121}{148.5}
\markpt{121.5}{142.5}
\markpt{121.5}{143}
\markpt{121.5}{156}
\markpt{121.5}{157}
\markpt{121.5}{158}
\markpt{122}{146.5}
\markpt{122}{154.5}
\markpt{122}{155.5}
\markpt{122}{156.5}
\markpt{122}{157.5}
\markpt{122.5}{154.5}
\markpt{122.5}{155.5}
\markpt{122.5}{156}
\markpt{122.5}{156.5}
\markpt{123}{153.5}
\markpt{123}{154}
\markpt{123}{154.5}
\markpt{123}{155}
\markpt{123}{155.5}
\markpt{123}{156}
\markpt{123}{156.5}
\markpt{123.5}{153.5}
\markpt{123.5}{154}
\markpt{123.5}{154.5}
\markpt{123.5}{159.5}
\markpt{124}{153.5}
\markpt{124}{154}
\markpt{124}{154.5}
\markpt{124}{158}
\markpt{124}{158.5}
\markpt{124}{159}
\markpt{124}{160}
\markpt{124}{160.5}
\markpt{124.5}{154}
\markpt{124.5}{154.5}
\markpt{124.5}{157.5}
\markpt{124.5}{158}
\markpt{125}{134.5}
\markpt{125}{135.5}
\markpt{125}{136.5}
\markpt{125}{137.5}
\markpt{125}{157.5}
\markpt{125}{158}
\markpt{125}{158.5}
\markpt{125.5}{133.5}
\markpt{125.5}{135}
\markpt{125.5}{136}
\markpt{125.5}{158}
\markpt{125.5}{158.5}
\markpt{126}{133.5}
\markpt{126}{134.5}
\markpt{126}{135.5}
\markpt{126}{158.5}
\markpt{126}{159.5}
\markpt{126}{160}
\markpt{126.5}{133.5}
\markpt{126.5}{134}
\markpt{126.5}{135}
\markpt{126.5}{136}
\markpt{126.5}{158.5}
\markpt{126.5}{159.5}
\markpt{126.5}{160}
\markpt{126.5}{160.5}
\markpt{127}{133.5}
\markpt{127}{157.5}
\markpt{127}{158}
\markpt{127}{163.5}
\markpt{127.5}{133}
\markpt{127.5}{133.5}
\markpt{127.5}{134}
\markpt{127.5}{137}
\markpt{127.5}{137.5}
\markpt{127.5}{138}
\markpt{127.5}{139}
\markpt{127.5}{139.5}
\markpt{127.5}{157.5}
\markpt{127.5}{158}
\markpt{127.5}{158.5}
\markpt{127.5}{164}
\markpt{128}{133.5}
\markpt{128}{134}
\markpt{128}{137}
\markpt{128.5}{137}
\markpt{128.5}{137.5}
\markpt{128.5}{162}
\markpt{129.5}{138}
\markpt{129.5}{139}
\markpt{130}{137}
\markpt{130}{137.5}
\markpt{130}{139.5}
\markpt{130.5}{137}
\markpt{131}{137}
\markpt{131}{137.5}
\markpt{132}{141}
\put(147,145){\makebox(0,0)[l]{\bfseries Even}}
\color{oddblue}\put(66,37){\makebox(0,0)[r]{\bfseries Odd}}
\color{deep}\put(19,183){\makebox(0,0)[r]{Im}}
\put(190,6){\makebox(0,0)[r]{Re}}
\end{picture}
\endgroup
\end{minipage}\hfill
\begin{minipage}[c]{0.49\linewidth}
\small
\noindent Four values show the two directions.
\[
\begin{array}{c@{\qquad}l}
 n&\sigma_s(n)\ \text{(rounded)}\\ \hline
 \color{oddblue}1&1\\
 \color{oddblue}3&0.86159\\
 \color{evenred}2&0.88518+0.26322\ii\\
 \color{evenred}6&0.76266+0.22679\ii
\end{array}
\]
The plot shows $1\le n\le 40\,000$.
The shaded sector stays empty for \emph{every} positive integer.
Section~\ref{sec:parity} proves the bounds
\[
\begin{aligned}
 \text{\color{oddblue}odd}\quad&-7^\circ<\arg\sigma_s(n)<4^\circ,\\
 \text{\color{evenred}even}\quad&5.9^\circ<\arg\sigma_s(n)<21^\circ.
\end{aligned}
\]
\end{minipage}

\medskip
\noindent The closures of the two classes stay away from the origin,
so a gap of at least $1.9^\circ$ separates them. How often does the
closure disconnect as the imaginary part varies?

\section{The exceptional heights}
At $s=-a+ib$ with $a>1$, consider the compact set
\[
 \clo_{\PP}(s)=
 \overline{\left\{\sigma_s(n)=\sum_{d\mid n}d^s:
  n\ge1,\ p\mid n\Longrightarrow p\in\PP\right\}} .
\]
Here and below $p$ denotes a prime. The set $\PP$ consists either of
all primes or of the primes $p\equiv1\pmod4$. Write $\delta=1$ or
$1/2$, respectively. As $b$ varies, the first contribution of $p$
rotates through the angle $b\log p$ at fixed modulus $p^{-a}$.

For all primes Defant \cite{Defant} proved finiteness of the number of
connected components in this half-plane. His Question~4.2 asks for the
set of parameters giving a connected closure. He proposed holding the
real part fixed and varying the imaginary part.
Our result concerns the frequency of disconnection on these lines.
For component counts with real exponents and twists by finite
characters see \cite{Zhu}.

Put $a=1+\lambda$ and let $\low(\lambda)$ and $\upp(\lambda)$ denote
the lower and upper limits, as $T\to\infty$, of
\[
 \frac1T\meas\{0\le b\le T:\clo_{\PP}(-1-\lambda+ib)
                                  \text{ is disconnected}\}.
\]
Define $E_1(c)=\int_c^\infty e^{-u}\dd u/u$ for $c>0$.

\begin{theorem}\label{thm:density}
For each $\lambda>0$ we have $\low(\lambda)>0$. For all sufficiently
small $\lambda>0$, $\upp(\lambda)<1$, and
\begin{equation}\label{eq:limits}
 \lim_{\lambda\downarrow0}\lambda\log\log\frac1{\low(\lambda)}
 =\lim_{\lambda\downarrow0}\lambda\log\log\frac1{\upp(\lambda)}
 =\cp,\qquad \frac{2\delta}{\pi}E_1(\cp)=\gp .
\end{equation}
Here $\gp$ is the limit of the finite maxima in \eqref{eq:gp}.
For all primes,
\begin{equation}\label{eq:cubic}
 \gp=\arctan\frac{\sqrt{1-x_0^2}}{2+x_0},\qquad
 16x_0^3+20x_0^2+12x_0-1=0,\qquad x_0>0 .
\end{equation}
This gives $\gp\simeq0.44825810$ and $\cp\simeq0.39896235$.
For the primes $1\bmod4$,
\[
 \arctan(1/5)-\arcsin(5^{-5})\le\gp\le\operatorname{arsinh}(1/5).
\]
\end{theorem}

The existence of a natural density at each $\lambda$ remains open
here. The critical cutoff is $y=\exp(c/\lambda)$. Above it the
total prime mass tends to $\delta E_1(c)$. For most heights the
logarithms of the tail products fill a disk of diameter close to
$2\delta E_1(c)/\pi$. Below it we need the largest gap permitted by
any choice of the finitely many prime phases. Equating these two
lengths gives \eqref{eq:limits}.

\section{Logarithms and finite chains}
Let $\TT=\C/(2\pi i\Z)$ carry its quotient metric.
For $|z|<1$ use the power series logarithms
\[
 G_e(z)=\log(1-z^{e+1})-\log(1-z),\quad
 e\in\{0,1,2,\ldots,\infty\},\quad z^{\infty+1}=0 .
\]
Write $V(z)=\{G_e(z):e=0,1,\ldots,\infty\}$.
Thus $G_0=0$ and $G_e(z)=z+O(|z|^2)$ uniformly in $e\ge1$ for
$|z|\le1/2$. For $z_p=p^{-a}e^{i\theta_p}$ put
\[
 K_y(a,\theta)=\sum_{\substack{p\in\PP\\p\le y}} V(z_p)
 \quad\text{in }\TT .
\]
All set sums are Minkowski sums. When $\theta_p=b\log p$, the
exponential of the infinite sum is precisely $\clo_{\PP}(s)$.
Indeed the compact exponent spaces allow passage to coordinatewise
limits, and the tails converge absolutely and uniformly for fixed
$a>1$. Finite exponents and finite products approximate every such sum.
The exponential is a homeomorphism of $\TT$ onto $\C^\times$.

For a nonempty compact metric space $K$, let $g(K)$ be the infimum of
the $r>0$ for which any two points can be joined in $K$ by a finite
chain with all steps $<r$. The reachability classes for a given $r$
are open and closed in $K$, are finite in number by compactness and
are separated by at least $r$. Hence $g(K)=0$ exactly for connected
$K$. Approximating the vertices of a chain and moving one summand
at a time give, respectively,
\begin{equation}\label{eq:chains}
 |g(K)-g(J)|\le2d_H(K,J),\qquad
 g(K+J)\le\max(g(K),g(J))
\end{equation}
in $\TT$, with $d_H$ the Hausdorff distance. In the first inequality
one prescribes the endpoints by starting with approximations to
them in the other set. Uniform convergence now gives measurability of
the exceptional heights.

\begin{lemma}\label{lem:gap}
The following limit exists and is positive.
\begin{equation}\label{eq:gp}
 \gp=\lim_{y\to\infty}\max_\theta g(K_y(1,\theta)).
\end{equation}
For fixed $a>1$ disconnection occurs on a set of positive lower density.
\end{lemma}
\begin{proof}
Let $p_0$ be the least allowed prime, $r=p_0^{-a}$, and put
$z_{p_0}=ir$ and every other $z_p=p^{-a}$. At $p_0$ the imaginary
parts for $e=1,2,3$ are $\arctan r$, $\arctan r+\arctan(r^3)$
and $\arctan r$, respectively. For $e\ge4$ they differ from
$\arctan r$ by at most $\arcsin(r^5)$. These angles lie in $(0,\pi)$.
The classes $e=0$ and $e\ge1$ therefore have distance at least
$\arctan r-\arcsin(r^5)>0$ in every finite sum containing $p_0$.

At $a=1$ this lower bound is uniform in $y$. The finite maxima exist by
continuity, since $G_e\to G_\infty$ uniformly on $|z|\le1/2$.
Each added set has chain gap $O(1/p)$. By \eqref{eq:chains} the maxima
eventually form a nonincreasing sequence, proving \eqref{eq:gp}.

For $a>1$ truncate so that the absolute tail is smaller than a
quarter of the above separation. Small changes of the finitely many
angles preserve a positive separation even after adding the whole tail.
The finite phase vector $(b\log p)_{p\le y,\,p\in\PP}$ is uniformly
distributed modulo $2\pi$ over long intervals. Indeed
every nonconstant character has nonzero frequency by unique
factorization. The open box of admissible angles has positive measure.
\end{proof}

For the split primes the lower bound in Theorem~\ref{thm:density}
follows from this proof. For the upper bound, take $r=|z|\le1/5$.
The nonzero exponents form a chain with steps at most
$-\log(1-r^2)-\log(1-r^3)$. To enter it use $G_1$ or $G_\infty$.
According to the sign of $\Re z$, one of the denominators $1\pm tz$
has modulus at least $\sqrt{1+r^2t^2}$ throughout $0\le t\le1$.
Integration bounds the shorter step by $\operatorname{arsinh}r$.
Apply \eqref{eq:chains}.

\section{The extremal gap for all primes}
Assume in this section that $\PP$ contains every prime.
Let $g_0$ be the right side of \eqref{eq:cubic}.
The cubic is strictly increasing for $x\ge0$ and its root satisfies
$0.0737<x_0<0.0738$. In particular $g_0>0.448$.

\subsection{Reduction to one projection}
Suppose that $\gp>h>g_0$. For odd $p$ the step from zero to $G_1$
has length at most $-\log(2/3)<0.406$, and successive steps are
smaller than this bound. For $p=2$ the steps between consecutive
positive exponents have length at most
$-\log(3/4)-\log(7/8)<0.422$. The limit exponent can always be
reached from a sufficiently high finite exponent.
Thus in every configuration with $g(K_y)>h$ the two groups
distinguished by $e_2=0$ and $e_2\ge1$ are internally connected
by steps $<h$. Every distance between the groups is at least $h$.

Let $y\to\infty$ through maximizing configurations and take a
coordinatewise convergent subsequence of the phases. Every difference
from the first group to the second involving only finitely many odd
primes still has cylinder distance at least $h$ from zero.
We take lifts in $\C$ using the specified $G_e$.

Since $\sum_{p>2}1/p=\infty$, there is a direction $e^{i\phi}$ such
that the reciprocal primes whose phases lie in any neighborhood of
that direction have divergent sum. Otherwise a finite cover of the
circle would give convergence. For every real $t$, differences from
arbitrarily far odd primes approximate $te^{i\phi}$. In a shrinking
neighborhood add terms $G_1(z_p)$ on the appropriate side until
$\sum1/p$ first exceeds $|t|$. The overshoot and the sum of the
$O(p^{-2})$ errors tend to zero.

Consequently, for each fixed lifted difference $D$ above,
$|D+te^{i\phi}|\ge h$ for all $t$.
Set $P(w)=\Im(e^{-i\phi}w)$. Minimizing over $t$ gives $|P(D)|\ge h$.
All these projections have the same sign, since changing exponents
one step at a time changes the lifted projection by less than $2h$.
We may reverse the direction to make the sign positive. The two sides
can choose their odd exponents independently. Thus for $z=z_2$,
every $e\ge1$ and every finite set $J$ of odd primes,
\begin{equation}\label{eq:proj}
 h\le |P(G_e(z))|-\sum_{p\in J}\operatorname{diam}P(V(z_p)).
\end{equation}

\subsection{The contribution of odd primes}
For $z_p=r e^{i\theta}$ let $X=r\sin(\theta-\phi)$,
$Y=r^2\sin\phi$, and put
\[
 D_\pm(t)=1\pm 2rt\cos\theta+r^2t^2,\quad
 A_\pm=\int_0^1\frac{\dd t}{D_\pm(t)},\qquad
 B_\pm=\int_0^1\frac{t\dd t}{D_\pm(t)} .
\]
Integration gives $P(G_1)=A_+X-B_+Y$ and
$P(G_\infty)=A_-X+B_-Y$. If $D$ is the diameter of these two
numbers together with zero, then
\[
 |Y|(A_-B_++A_+B_-)
 =|A_-P(G_1)-A_+P(G_\infty)|\le D\max(A_+,A_-).
\]
The inequality follows by dividing by the larger $A$ and using
convexity of the interval containing the three numbers.
Each ratio $(1+rt)^2/D_\pm(t)$ is nondecreasing on $[0,1]$.
Thus the mean of $t$ with weight $1/D_\pm$ is at least its mean
with weight $(1+rt)^{-2}$, by the covariance inequality for increasing
functions. Also $A_\pm\ge\int_0^1(1+rt)^{-2}\dd t$. It follows that
\[
 D\ge 2r^2|\sin\phi|\int_0^1\frac{t\dd t}{(1+rt)^2}
 =2\left(\log(1+r)-\frac r{1+r}\right)|\sin\phi| .
\]
The coefficients on the right for $3\le p\le31$ sum to more than
$w=0.144$. The first four terms of the alternating logarithm series
already give this strict lower bound. Writing $G_e(z)=X_e+iY_e$,
\eqref{eq:proj} and Cauchy's inequality yield
\begin{equation}\label{eq:w}
 h\le |Y_e|\,|\cos\phi|+(|X_e|-w)|\sin\phi|
 \le \sqrt{Y_e^2+(|X_e|-w)_+^2},\qquad u_+=\max(u,0).
\end{equation}

\subsection{The exponents one and four at the prime two}
By conjugation write $z=(x+i\sqrt{1-x^2})/2$. Put
\[
 X(x)=\tfrac12\log(5/4+x),\qquad
 Y(x)=\arctan\frac{\sqrt{1-x^2}}{2+x}.
\]
Then $G_1=X(x)+iY(x)$ and $G_\infty=-X(-x)+iY(-x)$.
For $t=|x|\ge x_0$ choose $G_1$ if $x\ge0$ and $G_\infty$ otherwise.
The square of the last bound in \eqref{eq:w} is
$Y(t)^2+(X(t)-w)_+^2$, a nonincreasing function on $[x_0,1]$.
Indeed, for $x_0\le t<1$ we have
\[
 \frac{Y'(t)}{X'(t)}=-\frac{t+1/2}{\sqrt{1-t^2}},\qquad
 (X(t)-w)_+\le\frac{t+1/2}{\sqrt{5+4t}}
 \le Y(t)\frac{t+1/2}{\sqrt{1-t^2}}.
\]
For the first inequality compare the endpoint bounds on $[x_0,1/5]$
and $[1/5,1]$ separately, using that both functions increase.
The second follows from $\sin Y\le Y$. The monotonicity extends to $t=1$ by continuity. Since $X(x_0)<w$, we obtain
$h\le g_0$.

For $|x|\le x_0$ take $G_4=G_\infty+\log(1-z^5)$.
Here $-w<X_4<0$. For the lower bound use $\Re z^5\le0$ when
$x\le0$, and $X(0)-\log(31/32)<w$ when $x\ge0$.
For the upper bound use $\log(33/32)<X(-0.075)$.
The angle $Y_4$ is positive and increasing, since
\[
 \sqrt{1-x^2}\,Y_4'(x)
 \ge \frac{1/2-x}{2(5/4-x)}-\frac5{31}>0.
\]
The identity
\[
 \Im\left((1+z+z^2+z^3+z^4)\overline{(1+z)}\right)
 =\frac{\sqrt{1-x^2}}{32}(16x^3+20x^2+12x-1)
\]
gives $Y_4(x_0)=Y(x_0)$, as both angles belong to $(0,\pi/2)$.
Again \eqref{eq:w} contradicts $h>g_0$.

Conversely, set $x=x_0$ and take every odd prime phase equal to
zero. The arguments for $e=2,3$ are at least $Y(-x_0)$ since
$\Im z^3,\Im z^4\le0$. For $e\ge5$ the argument is at least
$Y(-x_0)-\arcsin(1/64)>Y(x_0)$, using the bounds on $x_0$.
All nonzero exponents give angles below $\pi$. This separates the two
groups by $g_0$ for every cutoff and proves \eqref{eq:cubic}.

\section{Stability and the shape of the tail}
\begin{lemma}\label{lem:stab}
As $y\to\infty$ and $\lambda\downarrow0$, with no restriction on
their relative rates,
\[
 \max_\theta g(K_y(1+\lambda,\theta))=\gp+o(1).
\]
\end{lemma}
\begin{proof}
For the upper bound fix a large $P$. The maximum up to $P$ is
continuous in $a$. Every later local gap is $O(1/P)$, so
\eqref{eq:chains} gives the bound on letting $P\to\infty$.

For the lower bound fix $0<h<\gp$ and choose phases with
$g(K_y(1,\theta))>h$ for each sufficiently large $y$. Partition
this set into classes using steps $<h$. Each class has a representative
using only primes up to $P$, since one can remove each larger prime
in one step of length $<h$ for $P$ large. These representatives move
by $o_P(1)$ when $a$ changes to $1+\lambda$.

Each point of the new set also lies within $O(1/P)+o_P(1)$ of the
old set. Indeed the terms beyond $P$ that are present have the form
$p^{-\lambda}p^{-1}e^{i\theta_p}+O(p^{-2})$.
For a finite sum of planar vectors with coefficients in $[0,1]$ one
can preserve the sum while leaving at most two fractional coefficients.
Whenever three remain, move along a real linear dependence until one
hits an endpoint. Rounding the last two costs at most twice the
largest vector length. Apply this to the linear terms and replace the
selected vectors by $G_1(p^{-1}e^{i\theta_p})$. The total cost is
$O(1/P)$. The initial segment changes uniformly by $o_P(1)$.
Thus the new set lies in separated neighborhoods of the old classes
and meets each of them. Its gap is at least $h-O(1/P)-o_P(1)$.
Let $\lambda\downarrow0$, $P\to\infty$ and then $h\uparrow\gp$.
\end{proof}

For $Z=2^jy$, $j\ge0$, put $I_Z=\PP\cap(Z,2Z]$,
$m_Z=\sum_{p\in I_Z}p^{-a}$ and $S=\sum_{p\in\PP,\,p>y}p^{-a}$.
Fix $0<\eps<1/(4\pi)$. Call a block good if
\begin{equation}\label{eq:good}
 \sup_\phi\left|\frac1{m_Z}\sum_{p\in I_Z}p^{-a}
       (\cos(\theta_p-\phi))_+-\frac1\pi\right|\le\eps .
\end{equation}

\begin{lemma}\label{lem:disk}
Suppose $1<a\le2$, $y$ is sufficiently large in terms of $\eps$
and every block is good. In the plane the tail
$U_y=\sum_{p\in\PP,\,p>y} V(z_p)$ is path connected and satisfies
\[
 \overline B(0,(1/\pi-3\eps)S)
 \subset U_y\subset \overline B(0,(1/\pi+2\eps)S).
\]
\end{lemma}
\begin{proof}
The support function of $\sum_{p\in I_Z}[0,G_1(z_p)]$
differs from the numerator in \eqref{eq:good} by $O(Z^{-a}m_Z)$.
For the outer bound, allowing all exponents changes the linear
estimate by the same order. This gives the outer disk on summing
and an inner disk of radius $(1/\pi-2\eps)m_Z$ in each convex sum.

Divide a target in the stated inner disk among blocks in proportion
to $m_Z$. Each block retains a margin $\eps m_Z$. Round its fractional
representation as in Lemma~\ref{lem:stab} and add the residual to the
next target. Each error is $O(Z^{-a})$, smaller than the next margin
because $m_{2Z}\asymp Z^{1-a}/\log Z$ uniformly for $1<a\le2$
by the prime number theorem. The errors tend to zero and the sums
converge absolutely, giving an exact representation.

To join zero to any point of $U_y$, form the partial sums of its
chosen terms in order of increasing prime. Each segment between
consecutive sums lies in $U_y$. Indeed any fractional part of the new
term can be represented by complete later blocks, starting with
$I_{2Z}$ if the term belongs to $I_Z$, by the inner disk just proved.
Set the unused intervening terms equal to zero. The concatenated
segments converge to the desired endpoint by absolute convergence.
\end{proof}

\section{Simultaneous control at one height}
Choose a fixed finite angular net of mesh at most $\eps/3$. Require
the absolute deviations in \eqref{eq:good} to be $<\eps/2$ on the net.
This test implies goodness by the Lipschitz bound for the positive
part of cosine. For independent uniform angles the failure probability
is at most
\begin{equation}\label{eq:prob}
 C_\eps \exp(-c_\eps Z/\log Z).
\end{equation}
Indeed $w_p=p^{-a}/m_Z$ satisfies $\sum w_p^2\le\max w_p\ll\log Z/Z$.
The mean of the positive part is $1/\pi$. A centered summand before
weighting takes values in $[-1,1]$ and has exponential moment bounded
by $\cosh t\le e^{t^2/2}$ by convexity. Apply the exponential Markov
inequality to both signs and sum over the net. Each test has boundary
of measure zero, since the only possible atom of a weighted sum is
zero and both thresholds are positive.

\begin{lemma}\label{lem:transfer}
Set $\theta_p=b\log p$. For fixed $a,y,\eps$ as above, let $A$ be
a Borel event with boundary of measure zero on the angles up to $y$, of normalized torus
measure $\nu(A)$. The lower height density of $A$ together with
success of every tail test is at least
\[
 \nu(A)\left(1-\sum_{j\ge0} C_\eps
             \exp(-c_\eps 2^jy/\log(2^jy))\right).
\]
\end{lemma}
\begin{proof}
Finite collections satisfy the bound with the corresponding finite sum
by equidistribution and independence on the finite torus. We prove
that the upper density of failure in any block $Z\ge R$ tends to zero
as $R\to\infty$. Approximate the positive part of cosine uniformly
within $\eps/10$ by a trigonometric polynomial. Failure forces
\[
 |A_k(b)|=\left|\sum_{p\in I_Z} w_p p^{ikb}\right|\gg_\eps1
\]
for some nonzero integer $k$ in a fixed finite set. Expanding the
square, using $|\log(p/q)|\ge |p-q|/(2Z)$ and summing over the
integer distances from each $p$, gives
\[
 \frac1T\int_T^{2T}|A_k(b)|^2\dd b
 \ll_k \frac{\log Z}{Z}
     +\frac{Z}{T}\max_p w_p\sum_{1\le d\le2Z}\frac1d
 \ll_k \frac{\log Z}{Z}+\frac{\log^2 Z}{T}.
\]
Over $R\le Z\le\exp((\log T)^3)$ the sum of these bounds is
$O_k((\log R)/R+(\log T)^9/T)$.

For larger $Z$, partial summation with the fixed-modulus prime number
theorem \cite[Corollary 1.4]{TZ}, with modulus $2$ or $4$, gives
\[
 A_k(b)\ll_k T^{-1}+T\log Z\exp(-c\sqrt{\log Z})=o(1)
\]
uniformly on $[T,2T]$. Before normalization the integral is $\delta\int_{\log Z}^{\log(2Z)}
 e^{(1-a+ikb)v}\dd v/v$. Integration by parts in $e^{ikbv}$
bounds it by $O_k(m_Z/T)$. Differentiating the weight
$t^{-a+ikb}/\log t$ in the error integral costs at most a factor
$O_k(T)$ relative to the bound with absolute weights.
This proves the asserted tail control on $[T,2T]$ and hence on
$[0,T]$ by dyadic subdivision. Thus the upper height density of failure in at least one block
$Z\ge R$ is $O_\eps((\log R)/R)$. For fixed $a,y,\eps,A$,
take the lower limit as $T\to\infty$ for the tests with $Z<R$
and subtract this additive error. Then let $R\to\infty$. This order allows $\nu(A)$
to be arbitrarily small for each fixed $y$.
\end{proof}

\section{The two density bounds}
\begin{proof}[Proof of Theorem~\ref{thm:density}]
It remains to prove \eqref{eq:limits}. Take $y=\exp(c/\lambda)$.
By partial summation and the change of variables $u=\lambda\log t$,
\[
 S=(\delta+o(1))\int_y^\infty\frac{t^{-1-\lambda}}{\log t}\dd t
 \longrightarrow\delta E_1(c).
\]
The relative prime-counting error tends to zero uniformly for $t\ge y$.
The function $E_1$ decreases strictly from infinity to zero, so the
equation for $\cp$ has a unique solution.

For $0<c<\cp$ choose $\eps$ so small that, for all small $\lambda$,
$2(1/\pi-3\eps)S$ exceeds the maximum in Lemma~\ref{lem:stab}.
If all tests succeed, the translates of the tail by consecutive
vertices of a sufficiently fine chain in $K_y$ intersect.
Indeed the projected inner disks meet by the quotient metric.
Each translate is connected by Lemma~\ref{lem:disk}. The chains
therefore connect the entire sum. Lemma~\ref{lem:transfer} with the
full initial event gives
\[
 \upp(\lambda)\le C'_\eps\exp(-c'_\eps y/\log y),
\]
since the successive $Z/\log Z$ grow at least geometrically for large $y$.

For $c>\cp$, choose fixed $\eps,\xi>0$ small enough that some initial
configuration has gap $>2(1/\pi+2\eps)S+4\xi$. Vary every initial
angle by at most $\kappa\lambda$. The derivative of $G_e(z_p)$
with respect to the angle is $O(p^{-1-\lambda})$ uniformly in $e$,
by its power series. Since $\sum_{n\ge2}n^{-1-\lambda}\le1/\lambda$,
a sufficiently small fixed $\kappa$ keeps the Hausdorff displacement
below $\xi$. Throughout the resulting box the gap exceeds the
diameter bound for the tail. Split the initial sum into chain classes
at a step strictly between these two numbers. The classes remain
separated after adding the tail whenever all tests succeed.
Writing $\pi_{\PP}(y)=\#\{p\in\PP:p\le y\}$, we obtain
\[
 \low(\lambda)\ge\tfrac12(\kappa\lambda/\pi)^{\pi_{\PP}(y)} .
\]
Taking two logarithms of the reciprocal bounds gives a lower limit
at least every $c<\cp$ and an upper limit at most every $c>\cp$,
after multiplication by $\lambda$. This proves the assertion.
\end{proof}

The decimal values can be recovered by bisection in \eqref{eq:cubic}
and \eqref{eq:limits}, using
$E_1(c)=-\gamma_{\rm E}-\log c-\sum_{k\ge1}(-c)^k/(k\,k!)$
for $0<c<1$, where $\gamma_{\rm E}$ is Euler's constant.

\section{Bounds for the opening example}\label{sec:parity}
Take $a=9/5$, $b=\pi/\log 3$, $s=-a+\ii b$ and write $n=2^k m$
with $m$ odd. Put $z_p=p^s$ and $r_p=p^{-a}$. The contribution of
$p^e\Vert n$ is
\[
 F_p(e)=1+z_p+\cdots+z_p^e=\frac{1-z_p^{e+1}}{1-z_p}.
\]
For $|w|<1$, the tangents from the origin to the disk of radius
$|w|$ about $1$ give $|\arg(1-w)|\le\arcsin|w|$.

\smallskip
\noindent\textit{The odd part.}
Every $F_3(e)$ is positive. For $5\le p\le31$ set
$d_p=-\arg(1-z_p)$ and $v_p=\arcsin(r_p^2)$. When $e\ge1$ the angle
of $F_p(e)$ is in $[d_p-v_p,d_p+v_p]$. Including the angle zero
for $e=0$, we obtain, with both sums over these nine primes,
\[
 -4.583^\circ<\sum_p\min(0,d_p-v_p)
 \le\sum_p\max(0,d_p+v_p)<1.603^\circ .
\]
For $p>31$, writing $r=r_p$, we have in radians
\[
 |\arg F_p(e)|\le\arcsin r+\arcsin r^2
 \le\frac{r(1+r)}{\sqrt{1-r^2}}<1.04r .
\]
Each odd integer $j>31$ satisfies
$2j^{-a}\le\int_{j-2}^j t^{-a}\dd t$. Hence the remaining primes
contribute in absolute value at most
$1.04\cdot31^{1-a}/(2(a-1))$ radians, less than $2.388^\circ$.
The angle sum for $m$ lies between $-6.971^\circ$ and $3.991^\circ$.

\smallskip
\noindent\textit{The power of two.}
For $k=1,2$ direct evaluation gives angles
$16.560637\ldots^\circ$ and $13.743558\ldots^\circ$.
For $k\ge3$ we have
\[
 |\arg F_2(k)+\arg(1-z_2)|\le \arcsin(r_2^4).
\]
Thus $12.895^\circ<\arg F_2(k)<16.561^\circ$ whenever $k\ge1$.
Adding the odd part gives an angle between $5.924^\circ$ and
$20.552^\circ$. All sums stay in the principal range. Finally, for
$e\ge1$, $|F_p(e)|\ge(1-r_p^2)/(1+r_p)=1-r_p$, whence
$|\sigma_s(n)|\ge1/\zeta(a)>0$. Both parity classes are nonempty
and their closures are disjoint. This proves disconnection without
determining the number of connected components.

\smallskip
\noindent\textit{Reproducibility.}
The accompanying file \texttt{anc/parity.py} checks the numerical
inequalities with 192-bit ball arithmetic in Arb \cite{Arb}.
The files \texttt{figure.py} and \texttt{constants.py} reproduce
the plot and check the density constants, respectively.
The directory \texttt{anc/} includes all three output logs.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers and the geometry of divisor sums. He selected the parity example for the opening of this paper and requested the accompanying verification programs and logs.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, proof checks, references, numerical verification, figure and drafting. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}